\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1.12in,headheight=16pt,headsep=17pt,footskip=29pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype,enumitem}
\usepackage{xcolor,fancyhdr,needspace}
\definecolor{ink}{HTML}{182D43}
\definecolor{sea}{HTML}{006164}
\definecolor{pale}{HTML}{E4F1F0}
\definecolor{sand}{HTML}{F5E8DE}
\usepackage[bookmarksnumbered=true,colorlinks=true,urlcolor=sea,citecolor=sea,linkcolor=sea,
 pdfencoding=auto,psdextra,
 pdftitle={Interval exchanges with and without flips: spectral disjointness from strong mixing},
 pdfsubject={Ergodic theory and dynamical systems: spectral type of piecewise isometries of an interval},
 pdfkeywords={interval exchange, flips, piecewise isometry, strong mixing, spectral disjointness, Rajchman measure, Rauzy induction},
 pdfauthor={Sohail Farhangi (submitting contributor)}]{hyperref}
\renewcommand{\sectionmark}[1]{\markright{\S\thesection}}
\renewcommand{\subsectionmark}[1]{}
\setlist{itemsep=3pt,topsep=5pt,leftmargin=1.8em}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\makeatletter
\renewcommand{\@maketitle}{%
  \begingroup\centering
  {\LARGE\@title\par}
  \vspace{8pt}
  {\large\@author\par}
  \vspace{2pt}
  {\small\sffamily\bfseries\color{sea}100\% AI generated\par}
  \vspace{2pt}
  {\small Submitting contributor\enspace$\cdot$\enspace\@date\par}
  \endgroup
  \vspace{4pt}}
\makeatother
\title{\bfseries\color{ink}Interval exchanges with and without flips:\\
 spectral disjointness from strong mixing}
\author{Sohail Farhangi}
\date{26 December 2026}
\begin{document}
\maketitle

\begin{abstract}
Every bijective piecewise isometry of a bounded interval with finitely many pieces is spectrally disjoint, modulo constants, from every strongly mixing probability-preserving transformation. In particular, every interval exchange transformation has purely singular spectrum.
\end{abstract}

\noindent{\small\textit{2020 Mathematics Subject Classification.}
Primary 37E05; Secondary 37A30, 37A25.}

\section{Introduction}\label{sec:intro}

Katok proved that no interval exchange transformation by translations
is strongly mixing \cite{Katok}. Can even a part of its mean-zero
spectrum occur in a strongly mixing system? We give a negative answer,
including when some or all of the exchanged intervals are reversed.

Let $I$ be a bounded interval of positive length with normalized
Lebesgue measure. By a \emph{piecewise isometry} we mean a bijection
$T:I\to I$ modulo endpoints, with a finite partition into intervals
$I_1,\ldots,I_d$ such that $T(x)=\varepsilon_j x+c_j$ on the interior
of $I_j$, where $\varepsilon_j\in\{-1,1\}$. The images partition $I$
up to endpoints, so $T$ preserves length. A branch with
$\varepsilon_j=-1$ is a \emph{flip}.
We reserve \emph{IET} for an ordinary interval exchange transformation
(all signs positive) and say \emph{IET with flips} if at least one
sign is negative. Write $U_T f=f\circ T$ on complex $L^2(I)$, with
inner product linear in the first argument.

\begin{mainthm}\label{thm:main}
Let $T$ be a bijective piecewise isometry of an interval as above.
For every nonzero $f\in L^2(I)$,
\begin{equation}\label{eq:limsup}
           \limsup_{n\to+\infty}|\langle U_T^n f,f\rangle|>0 .
\end{equation}
Equivalently, $U_T^n f\rightharpoonup0$ as $n\to+\infty$ implies
$f=0$. The maximal spectral type of $T$ is mutually singular with
every Rajchman measure on the circle. In particular:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $T$ is spectrally disjoint, modulo constants, from every strongly
mixing probability-preserving transformation.
\item $T$ has purely singular spectrum.
\end{enumerate}
\end{mainthm}

Here a finite positive measure is \emph{Rajchman} if its Fourier
coefficients tend to zero at infinity. Spectral disjointness modulo
constants means mutual singularity of the spectral measures of any
two mean-zero vectors, one from each system. Already for ordinary
IETs, statement~(i) answers
Question~1 of Farhangi, Moreira and Zelada \cite[\S8, p.~34]{FMZ}.
Statement~(ii) answers, in particular, Question~1.1 of
El Abdalaoui, Nogueira and de la Rue \cite[p.~82]{ENR},
the question raised by Lema\'nczyk \cite[p.~8568]{Lem09}, and
Question~36 of Fayad and Krikorian \cite[p.~1942]{FK}.

All statements concern the measure-preserving system. Values at the
finitely many cuts have no effect: we can discard their forward and
backward orbits, a null set. In particular we need not impose the
same one-sided continuity convention on translated and reflected
branches; compare \cite{GL}. We allow reducible permutations,
connections and marked cuts between branches that agree. The
partition must be finite and the ambient space one-dimensional.

\subsection{From typical spectral properties to a universal question}

Interval exchanges have been a source of examples in spectral theory
since the 1960s. Oseledets \cite{Oseledets} used them in the study
of finite spectral multiplicity, including an ergodic example with
non-simple spectrum. In a different direction, Katok and Stepin
\cite{KS} used periodic approximation to obtain simple continuous
spectrum off the constants for almost every three-interval exchange
with reversing permutation. Already these results suggest two
different problems: which properties are typical, and which hold
regardless of the lengths?

For the metric theory of ordinary IETs one fixes an irreducible
permutation and takes
Lebesgue measure on the simplex of lengths. Rauzy's induction
\cite{Rauzy} made it possible to study a whole family by following
successive first-return maps. Masur \cite{Masur} and Veech
\cite{Veech82} proved unique ergodicity for almost every exchange.
Veech's work on generic spectral properties \cite{Veech84} gave,
among other things, almost-sure rigidity and rank one, hence simple
spectrum. He also established weak mixing for a large class of
permutations and asked whether the only obstruction to almost-sure
weak mixing was the obvious one: a permutation that merely rotates
the interval, viewed as a circle.

The breakthrough came from Avila and Forni's \cite[Theorem~A]{AF}, who showed that for \emph{every}
irreducible permutation that is not a rotation, we have weak mixing
for almost every length vector. The point was to exclude all
nonconstant measurable eigenfunctions at once. Veech's criterion
turns a putative eigenvalue into a condition on the iterates of a
line modulo the integer lattice. Avila and Forni overcame the
difficulty of controlling the exceptional parameters along that
line, including in higher genus where the earlier criterion alone
had not settled the question. Their theorem completed the metric
dichotomy. Avila, Forni and Safaee \cite{AFS} subsequently obtained
quantitative bounds on averages of correlations for regular
observables.

Weak mixing excludes atoms of the mean-zero spectral type. It does
not imply decay of Fourier coefficients along the full sequence of
integers. Indeed, for a rigid transformation there are $n_j\to\infty$
such that $U_T^{n_j}\to I$ strongly, so the limsup in
\eqref{eq:limsup} equals $\|f\|_2^2$ for every $f$. Thus the metric
theorems allow a typical exchange to have continuous singular spectrum
off the constants and to satisfy Theorem~\ref{thm:main} by the same
sequence for all functions. Compare also Chaika \cite{Chaika}, who
proved disjointness of each fixed ergodic transformation from almost
every IET. Here the exchange is arbitrary and the other system ranges
over the whole class of strongly mixing transformations.

Even for three intervals, a rigidity sequence need not exist;
see, for instance, Yancey \cite{Yancey}. Donald Robertson
\cite[Theorem~1 of the preprint]{Robertson} proved that for every
irreducible permutation of type~W on $d$ letters, the normalized
length vectors giving mildly mixing IETs form a set of full Hausdorff
dimension $d-1$. This includes the three-interval reversal $(3,2,1)$.
Since a mildly mixing system has no nontrivial rigid factor, the
nonrigid IETs in each of these simplices have full Hausdorff dimension
despite having Lebesgue measure zero.

Katok's argument \cite{Katok} applies to every IET
and yields partial rigidity. To see the limitation of this information,
suppose that along a sequence the powers have a weak operator limit
$\alpha I+(1-\alpha)P$ with $P$ a contraction. On a weakly stable
vector $f$ one would have $\alpha f=-(1-\alpha)Pf$. This rules out
$f\ne0$ if $\alpha>1/2$, but the argument stops there. In fact
partial rigidity alone is insufficient: there are partially rigid
systems with a Lebesgue component in their spectrum
\cite{Ageev,ElA}.

\subsection{The two questions and the case of three intervals}

Berk \cite[p.~1]{Berk} traces the search for spectral properties
common to \emph{all} IETs back to Veech \cite{Veech84}. One concrete
version of that search asks whether an IET can have any absolutely
continuous spectral component. El Abdalaoui, Nogueira and de la Rue
\cite[Question~1.1]{ENR} formulated the singularity question explicitly
in 2005. It appears again in Lema\'nczyk's 2008 lectures
\cite[p.~12]{Lem08}, his encyclopedia article \cite[p.~8568]{Lem09},
and El Abdalaoui \cite[Question~1]{ElA}. Fayad and Krikorian included it
in their ICM problem list \cite[Question~36]{FK}; see also
Kanigowski and Lema\'nczyk \cite[\S11.2.1]{KL}.

Farhangi, Moreira and Zelada \cite[\S8, Question~1]{FMZ} explicitly
distinguished this problem from the stronger one: can the spectral
type of an IET overlap that of \emph{any} strongly mixing system?
The distinction matters because a mixing system can itself have
purely singular spectrum; see Fayad \cite{Fay}, for example. It also matters that the question is
spectral. Disjointness in the sense of Furstenberg asks for the
product measure to be the only joining. Spectral disjointness implies
this: the conditional expectation operator associated to a joining
intertwines the two Koopman operators and must vanish on the mean-zero
space when the spectral types there are mutually singular. Ordinary
disjointness, on the other hand, only rules out intertwiners arising
from nontrivial joinings. In particular, partial rigidity
already gives disjointness from mixing in the joining sense
\cite[Theorem~6]{FMZ}, by
taking the mixing coefficient of the second system to be one.

For three intervals, El Abdalaoui \cite[p.~1 of the preprint]{ElA}
observed that the singularity assertion in the ergodic case could be
deduced from work of Guenais \cite{Guenais}. Przemys\l aw Berk
\cite[Theorem~1.1]{Berk} proved the full spectral disjointness
assertion for \emph{every} three-interval exchange. In the nontrivial
rotation model, one builds a tower over a rotation whose height is
one plus an interval indicator. Denjoy--Koksma bounds at the
denominators of the rotation constrain the weak limits of powers of
the Koopman operator. This gives an obstruction to a Rajchman
component. Berk's separate theorem on light mixing
\cite[Theorem~1.2]{Berk} concerns joinings.

There is a useful continuous-time comparison. Fr\k{a}czek and
Lema\'nczyk \cite[Corollary~5.2]{FL04} obtained spectral disjointness
from mixing flows for special flows over irrational rotations under
bounded-variation roofs bounded away from zero. For such roofs over
arbitrary ergodic IETs their result in \cite[Theorem~7]{FL05} concerns
Furstenberg disjointness from mixing flows. In higher genus one
cannot in general start with a rotation as the base. Our proof uses
returns of the IET itself and retains the original integer time at
every stage.

\subsection{What changes when intervals can be flipped?}\label{sec:flip-history}

The contrast with the metric theory above is striking. Fix an
irreducible permutation and a nonempty set of branches to be reversed.
Nogueira \cite[Theorem~1]{Nogueira} proved that for almost every
length vector there is a periodic point at which the return reverses
orientation. Near this point the return is a reflection, so twice the
return time is a period for a whole interval. In particular, almost
every such exchange fails to be ergodic.

A periodic interval controls only part of the spectrum. Indeed,
Nogueira, Pires and Troubetzkoy \cite[Theorems~A and C]{NPT}
bounded the numbers of periodic and minimal components and showed
that the two kinds can coexist even for an irreducible permutation.
If a function is supported on the invariant union of the iterates
of the periodic interval, its autocorrelation returns to its initial
value at multiples of a fixed period. For a function supported on
a minimal component, this observation gives no information.

There are also exchanges with flips that are minimal on the entire
interval. Linero Bas and Soler L\'opez constructed minimal uniquely
ergodic examples with $d$ intervals and $k$ flips for every $d\ge4$
and $1\le k\le d$ \cite{LS18}, and minimal but not uniquely ergodic
examples on ten intervals for every $1\le k\le10$ \cite{LS23}.
For Hausdorff dimension bounds on the exceptional set of minimal
exchanges with flips, see Skripchenko and Troubetzkoy \cite{ST}.
Theorem~\ref{thm:main} treats all these cases by the same reduction:
we double the interval, keeping the time of each iterate unchanged.

\subsection{Spectral reduction}\label{sec:spectral}

We give the reduction explicitly so that no assumption about the
multiplicity of the spectrum enters the proof. Write
$\mathbb T=\mathbb R/\mathbb Z$. For a vector $f$, let $\sigma_f$ be
the positive measure characterized by
\[
 \langle U_T^n f,f\rangle
     =\int_{\mathbb T}\exp(2\pi i n s)\,d\sigma_f(s)
       \qquad(n\in\mathbb Z).
\]
A vector is \emph{weakly stable} if $U_T^n f\rightharpoonup0$ as
$n\to+\infty$. It has this property if and only if $\sigma_f$ is
Rajchman. Indeed, decay for positive $n$ gives decay for negative
$n$ by conjugation. If the autocorrelations decay, first test against
$U_T^k f$ for every fixed integer $k$, then use density in the closed
cyclic subspace of $f$ and orthogonality to its complement.

\begin{lemma}\label{lem:raj}
If a unitary operator on a separable Hilbert space has no nonzero
weakly stable vector, its maximal spectral type is singular with
respect to every Rajchman measure.
\end{lemma}
\begin{proof}
The Rajchman property passes from a measure $\nu$ to each finite
positive measure absolutely continuous with respect to $\nu$: approximate
the Radon--Nikodym derivative in $L^1(\nu)$ by trigonometric polynomials.
Each approximant gives just a finite sum of translates of the Fourier
coefficients, with error bounded uniformly in the frequency.

If $\sigma_f$ and a Rajchman measure $\nu$ are not mutually singular,
take the minimum of their densities with respect to $\sigma_f+\nu$.
It defines a nonzero measure $\omega$ dominated by both. The vector
$\sqrt{d\omega/d\sigma_f}$ in the cyclic model $L^2(\sigma_f)$
has spectral measure $\omega$ and is therefore weakly stable.
This is impossible. Finally, the maximal type is represented by a
countable positive weighted sum of vector measures from a dense set,
with weights chosen to make the sum finite. Singularity with respect
to a fixed $\nu$ passes to this sum.
\end{proof}

For a strongly mixing probability-preserving map $S$, the correlations
$\langle U_S^n g,h\rangle$ tend to zero for all $g,h\in L^2_0$,
the space of mean-zero functions. Hence every mean-zero spectral
measure is Rajchman. This remains valid for an endomorphism: extend
its autocorrelations to negative indices by conjugation, or take its
natural extension. Haar measure on the circle is also Rajchman.
Lemma~\ref{lem:raj} therefore gives both conclusions of
Theorem~\ref{thm:main} once we exclude nonzero weakly stable vectors.

In the terminology of \cite[Theorem~5 and Corollary~5(i)]{FMZ}, the same argument
applies to every mixing \emph{unitary representation} of $\mathbb Z$.
Consequently $L^2_0(T)$ is $\mathcal U$-generated as a Hilbert space
for $\mathcal U=\beta\mathbb Z\setminus\mathbb Z$. Indeed, vanishing
of all matrix coefficients along every free ultrafilter is precisely
vanishing at infinity. This does not identify a single generating
ultrafilter.

\subsection{Removing flips without changing time}\label{sec:cover}

Keeping track of the orientation in a second coordinate lets us
arrange every lifted branch as a translation. For the two-sheet
coordinate change see Jay \cite[\S5.1, Theorem~4]{Jay}; its geometric
counterpart is the orientation double cover of the suspension surface
in Dynnikov and Skripchenko \cite[\S5.3 of the preprint]{DS}. We give
the short argument to make its consequence for spectral measures explicit.

\begin{proposition}[Orientation double cover]\label{prop:cover}
Let $T$ be a bijective piecewise isometry of an interval with $d$
pieces. There are an ordinary IET $S$ on at most $2d$ intervals
and a measure-preserving factor map $\pi$ from $S$ to $T$ such that
\begin{equation}\label{eq:cover}
 \langle U_S^n(f\circ\pi),g\circ\pi\rangle
       =\langle U_T^n f,g\rangle
       \qquad(f,g\in L^2(I),\ n\in\mathbb Z).
\end{equation}
In particular, $\sigma_{f\circ\pi,S}=\sigma_{f,T}$.
\end{proposition}

\begin{proof}
Rescale $I$ to the unit interval, ignoring endpoints. Write
$\varepsilon(x)=\varepsilon_j$ on $I_j^\circ$. Give the two copies
of $I$ equal mass and set
\[
   \widetilde T(x,s)=(Tx,s\varepsilon(x)),
       \qquad (x,s)\in I\times\{+1,-1\}.
\]
This is invertible modulo null sets: from an image $(y,t)$ we recover
$x=T^{-1}y$ and then $s=t\varepsilon(x)$. It preserves the product
measure since $T$ preserves length and the map on each two-point
fibre is a permutation.

Lay out the two copies in opposite directions, using
\[
   \Phi(x,+1)=x,\qquad \Phi(x,-1)=2-x .
\]
This identifies the product space with $[0,2)$ with normalized
length. A translation stays on the same sheet, whereas a reflection
switches sheets. More explicitly, on $\Phi(I_j^\circ\times\{s\})$
the slope of $S=\Phi\widetilde T\Phi^{-1}$ is
\[
        \underbrace{(s\varepsilon_j)}_{\Phi\ \text{on the target}}
        \ \cdot\ \underbrace{\varepsilon_j}_{T}
        \ \cdot\ \underbrace{s}_{\Phi^{-1}\ \text{on the source}}
        =1 .
\]
Thus $S$ rearranges at most $2d$ intervals by translations. Taking
each source interval and its image closed on the left and open on
the right gives an ordinary IET.

Now $\pi(\Phi(x,s))=x$ defines a measure-preserving map with
$\pi S=T\pi$. Consequently $f\mapsto f\circ\pi$ is an isometry
intertwining the Koopman operators. This proves \eqref{eq:cover}.
Taking $g=f$ gives equality of every Fourier coefficient of the two
spectral measures, hence equality of the measures themselves.
\end{proof}

A nonzero $f$ violating \eqref{eq:limsup} for $T$ would therefore
give a nonzero $f\circ\pi$ violating it for $S$. In contrast to a
first-return construction, the lift compares the two systems at
\emph{exactly the same integer times}. Each original length occurs
twice in the lifted partition, so the lifted length vectors lie in
a null set of the full $(2d-1)$-dimensional simplex. An almost-everywhere
theorem there would not suffice. We require no ergodicity of the
lift and will prove \eqref{eq:limsup} for every ordinary IET.

\subsection{Outline of the proof}

After the reduction in Proposition~\ref{prop:cover}, all branches
are translations. A first return to a short interval now has two
descriptions. It is a
segment of an orbit of $T$, with an integer duration. It is also
a word in the letters of an induced exchange. In the first
description, weak stability controls correlations at times that
escape to infinity. In the second, each letter has a distinct
starting time. The argument makes these two facts incompatible.

\paragraph{Return times and matrices.}
Section~\ref{sec:charts} constructs a compact family of limiting
first-return maps. The recurrence used below takes place in this
family; we do not assume that the given exchange is recurrent in
any prescribed compact set of the Rauzy--Veech space.
Section~\ref{sec:clock} assigns to each occurrence of a letter a
monomial recording the letters that precede it. The resulting
matrices are versions of the spectral cocycle of Bufetov and
Solomyak \cite{BS}. Their products are still prefix matrices, so
their Laurent coefficients belong to $\{0,1\}$. A hypothetical
weakly stable vector gives a lower bound on their size after
normalization by the square root of the time expansion.

\paragraph{Two support conditions.}
For a normalized product $F_n$, examine $F_n^*F_n$ at the initial
state and $F_nF_n^*$ at the terminal state. The first counts pairs
of starts in \emph{one} word; the second compares two starts that
may lie in \emph{different} words. In the first case, bounding the
time difference bounds the length of the intervening word, giving
only finitely many possible frequencies. In the second, normalization
bounds the time difference but may still leave infinitely many
frequencies. Section~\ref{sec:gram} uses recurrence to obtain an exact
convolution identity between the two limiting arrays.

\paragraph{A finite identity.}
In Section~\ref{sec:boundary} we translate and truncate the first
array. The second support condition confines all errors to two
boundary layers. In rank $k$ we have order $R^k$ translates but only
$O(R^{k-1})$ boundary conditions. Canceling the errors gives a
polynomial relation, hence a one-dimensional subquotient whose
multiplier is the time expansion.

\paragraph{Why expansion is impossible.}
This line is a quotient inside a tensor product; individual
coefficients of that product need not stay bounded. Surface duality
in Section~\ref{sec:duality} and a splitting argument for rational
cocycles in Section~\ref{sec:algebra} let us compare two individual
products instead. At recurrent endpoints the ratio of the two
relevant nonzero coefficients stays bounded, whereas the supposed
multiplier grows exponentially. Section~\ref{sec:end} assembles the
contradiction.

\section{A recurrent family with the original clock}\label{sec:charts}

In Sections~\ref{sec:charts}--\ref{sec:algebra}, $T$ denotes an
ordinary IET. Suppose that it admits a nonzero weakly stable vector.
We use first returns to describe long pieces of orbits.  There are
two different times to keep track of: the number of letters in a return
word and the number of iterates of the original transformation that the
word represents.  It is the second number that enters the spectral
theorem.  In particular, we will never assume that a weakly stable vector
for a tower gives one for the map on its base.

\subsection{Reduction to an ergodic interval model}

Use half-open intervals, with the domain labels in the top row and their
images in the bottom row.  Even when two adjacent branches have the same
translation, we retain a marked cut if the branches carry different
itineraries.  Call an exchange on at least two letters \emph{regular} if
the orbits of its interior domain cuts are infinite and pairwise disjoint
(the no-connection condition).  For Keane's minimality theorem and the facts about
induction used here, see \cite{Keane}, \cite[\S\S1.1--1.4]{MMY}
and \cite[Theorem~3.3 and \S4]{DP}.

To compare the conventions for connections, write $D_t$ and $D_b$
for the interior left endpoints in the two rows and take the left
endpoint of the whole interval to be $0$. Then $T$ maps
$D_t\cup\{0\}$ bijectively onto $D_b\cup\{0\}$. For irreducible
rows with at least two letters, $T(0)\ne0$ and $T^{-1}(0)\in D_t$.
Thus a positive iterate from $D_t$ to $D_t$ passes through $D_b$
after one step, or after two if the first step hits $0$. Conversely,
an orbit segment from $D_b$ to $D_t$ (possibly of length zero)
extends one or two steps backwards to a positive return from $D_t$.
This explains why the no-connection formulation in \cite{MMY}
also applies with marked cuts.

If the two rows have a common proper nonempty initial set of letters,
the corresponding initial interval and its complement are invariant.
Split there.  For an irreducible pair on at least two letters,
compare the last domain
interval $I_a$ and the last image interval, say the image of $I_b$.
Their labels are distinct.  A strict comparison gives a right Rauzy
step: remove the shorter length at the right end and take first return
to the remainder.  This preserves the number of letters.  In a tie,
the image of $I_b$ is exactly $I_a$.  Delete $I_a$ and use the word
$ba$ on $I_b$; the other surviving intervals return after one step.
This loses a letter.  At each operation we concatenate the old words,
so their lengths still count original iterates.

If the strict right steps continue indefinitely, the exchange is
regular, hence minimal.  Otherwise a tie reduces the number of letters,
as does passing to either part of a split.  Recursion therefore represents
the original system by finitely many invariant pieces, each a finite
tower over a regular exchange or over a one-letter identity.  Here a
tower over $R$ with height function $H$ consists of the points
$(x,j)$ with $0\le j<H(x)$; the top maps to $(Rx,0)$ and all other
levels go up by one.  The positive integer $H$ is constant on each
label of $R$.  A tower over a one-letter identity is periodic and
cannot support a nonzero weakly stable vector.

A direct integral of pure point systems can have continuous spectrum.
For that reason, it is important here that the ergodic decomposition
on the remaining pieces is \emph{finite}.
Here is a direct argument.  Let $R$ be a regular exchange on $q$
letters.  Minimality implies that every invariant probability has full
support and no atoms.  Ordinary right induction gives intervals shrinking
in length to zero by \cite[Theorem~4.7]{DP}.  At each stage the $q$
return towers partition the original base up to endpoints: at a single
step the removed interval is stacked over its preimage, and one iterates
this construction.  Each level is a translated subinterval of length
at most the length of the inducing interval.

Fix a finite vector $u$ of continuous tests on the closed base interval.
At stage $n$, sum one sample of $u$ per level in the $i$th tower to
obtain a vector $v_{n,i}$, and denote the bottom by $J_{n,i}$.
For every invariant probability $\mu$,
\[
  \int u\,d\mu=\sum_{i=1}^q \mu(J_{n,i})v_{n,i}+o(1).
\]
Indeed, every level has the mass of its bottom, and the error is bounded
by the modulus of continuity at the mesh of the partition.  For any
finite list of invariant probabilities, the matrix of these columns
is thus a limit of matrices of rank at most $q$.  Its rank is at most
$q$ as well.  Distinct ergodic probabilities are mutually singular,
hence linearly independent as measures.  Continuous tests separate
measures and so span the dual of any finite-dimensional space of them.
Choosing tests on the span of any finite list of distinct ergodic
probabilities shows that the list has at most $q$ members.

Each invariant base probability $\mu$ lifts by putting $\mu$ on each
level and dividing by $\int H\,d\mu$.  Conversely invariance forces
equal masses on corresponding subsets of a column and induces an
invariant probability on the bottom after normalization.  Ergodicity
is equivalent on the two sides, since invariant sets are obtained by
saturating invariant subsets of the bottom.  By ergodic decomposition,
normalized length on each nonperiodic piece is a finite mixture of ergodic tower
probabilities.  The corresponding invariant summands of $L^2$ are
orthogonal, and projection onto each commutes with the Koopman operator.
The given vector therefore has a nonzero weakly stable restriction to
one such summand.

If the chosen base is $[u,v)$ with ergodic probability $\mu$, the
coordinate $x\mapsto\mu([u,x))$ is continuous and strictly
increasing.  It takes $\mu$ to length and conjugates each branch of
$R$ to a translation: the distance between the images of any two points
in the branch equals the $\mu$-mass of the interval between them.
Lay out the tower in this coordinate, keeping the bottom contiguous and
giving every other level the length of its bottom interval.  Rescale all
lengths together to total length one.  This gives a Lebesgue ergodic
interval exchange $T$ on $[0,1)$, conjugate to the selected component
with one iterate still equal to one original iterate.

Henceforth $f$ denotes a nonzero weakly stable vector in this model,
taken real by selecting a nonzero real or imaginary part, and normalized
by $\|f\|_2=1$.  Its spectral measure $\sigma$ is a probability,
invariant under inversion since $f$ is real.  It is atomless, since
an atom would give a nonzero eigenprojection of $f$, contrary to weak
stability.

\subsection{Limiting return maps and integer times}

Let $J_n$ be intervals of lengths $a_n\to0$ and let $x_n$ be the
increasing affine bijection from $[0,1)$ to $J_n$.  We describe first
return to $J_n$ in these unit coordinates.

We need a limiting return map together with more information than
its scaled return times. For example, two times $h_{n,1}$ and
$h_{n,2}$ could have equal scaled limits while their difference
stays equal to $1$, stays equal to $0$, or tends to infinity. These
three cases have different consequences for the spectral measure of
$f$. The following definition retains the distinction.

\begin{definition}\label{def:chart}
A \emph{chart} with $d$ letters is limiting data realized as follows.
There are disjoint good intervals $I_{n,i}\subset[0,1)$,
$1\le i\le d$, whose endpoints converge to those of the domain
intervals $I_i$ of an exchange $S$ with widths $\lambda_i>0$ and
$\sum_i\lambda_i=1$.  On $x_n(I_{n,i})$ the first return time is a
constant $h_{n,i}$, and every $T^j$, $0\le j\le h_{n,i}$, acts there
by translation.  The return translations in unit coordinates converge
to the translations of $S$, and
\[
             a_n h_{n,i}\longrightarrow \widetilde r_i
             \quad\text{with}\quad 0<\widetilde r_i<\infty .
\]
We include in the data the pointwise limit
$\varphi(\ell)=\lim_n \ell^{\mathsf T}h_n$ for $\ell\in\mathbb Z^d$,
taken in the one-point compactification
$\mathbb Z\cup\{\infty\}$.
\end{definition}

The last limits can always be obtained by a common subsequence.  A
finite value means eventual equality to that integer; the other case
means escape in absolute value.  Thus the finite locus $L$ is a
subgroup and $t=\varphi|_L$ is a homomorphism to $\mathbb Z$.
It is $L$ that is saturated: if a nonzero multiple of an integer
combination stabilizes, the combination itself stabilizes.
Multiplication by $a_n$ shows that $\widetilde r^{\mathsf T}\ell=0$
on $L$.  We do not assume the converse.

By disjointness of the first-return levels,
\[
  0<\lambda^{\mathsf T}\widetilde r
    =\lim_n\sum_i |I_{n,i}|\,a_n h_{n,i}\le 1 .
\]
We call this number the area.  The omitted part of the unit base has
length tending to zero, but its return times could be very large;
this is why the area need not be one.

\begin{lemma}\label{lem:chart-operations}
Charts exist.  They are preserved by a fixed finite first-return
construction on the limiting exchange, with branches marked by their
itineraries.  They are also preserved by taking limits with positive
finite limiting roofs on the surviving letters, deleting letters of
vanishing width.
\end{lemma}

\begin{proof}
Let $q$ be the number of letters on the regular bottom of our model.
Take a sequence of shrinking right Rauzy intervals there.  At each
stage the $q$ towers, with heights now counted in $T$-time,
cover the model.  Choose a tower of area at least $1/q$ and induce
again on its bottom $J_n$.  A single exchanged interval is admissible;
induction on it consists of finitely many left and right Rauzy steps
and gives a regular exchange on $q$ letters
\cite[remark after Proposition~3.16 and Theorems~3.17, 4.3]{DP}.
Each new return starts by traversing the chosen tower.  Hence
$a_n h_{n,i}\ge 1/q$ for every new letter, where $a_n=|J_n|$.
Pass to a subsequence fixing the orders of the labels and making the
relative widths converge.  Delete letters of limiting width zero.
For each remaining letter the area bound gives an upper bound on
$a_n h_{n,i}$.  Extract limits of these heights and of the clock
function.  The limiting widths and orders determine the translations,
so the resulting data form a chart.

Next let $J$ be a subinterval of the unit base of $S$, of length $u>0$.
Suppose its first-return partition is finite, each branch following one
word of old letters until return.  Write $A_{Ii}$ for the number of
occurrences of $i$ in the word of branch $I$.  On a compact interval
inside that branch, the successive pre-return positions lie inside
their prescribed old letters; after the initial position they stay
outside $J$ until the final image lies inside $J$.  All these conditions
hold with a positive margin from the relevant endpoints: the images
of the open branch are open intervals translated along its itinerary.
The finitely many tests therefore persist for the approximating returns
to $J_n$.  In particular, the return to $x_n(J)$ is a \emph{first}
return, since visits to $x_n(J)$ can occur only at visits to $J_n$.
Exhaust each branch by such compact intervals, letting the trimming
decrease sufficiently slowly with $n$.  In the new unit coordinates
the return translations converge, and the data satisfy
\[
 h'_n=Ah_n,\qquad \widetilde r'=uA\widetilde r,\qquad
 \varphi'(\ell)=\varphi(A^{\mathsf T}\ell).
\]
The first equality is exact on the good branches.  This argument
includes a tie and restriction to an invariant interval, even if the
approximating exchanges have neither feature.  If the limiting towers
cover the entire old base, partitioning each old letter into levels
gives $\lambda=u A^{\mathsf T}\lambda'$.  Thus the area is unchanged
in this case.

Finally consider a converging sequence of chart data with fixed orders,
restricting the clock functions to combinations of the surviving
letters by inserting zeros at the deleted indices.  From a realization
of chart number $j$, take one interval of length below $1/j$ that
approximates its endpoints, translations and surviving scaled heights
within $1/j$.  Require the same accuracy on the first $j$ integer
vectors in a fixed enumeration, using any compatible metric on
$\mathbb Z\cup\{\infty\}$.  These intervals realize the limit: the
deleted widths tend to zero, and their heights are irrelevant.  In
particular the limiting clock has all the stated subgroup properties.
\end{proof}

\subsection{Why a chart cannot collapse to one letter}

Choose the least number $d$ of letters attainable by any chart of this
model, without first fixing its area.  We use weak stability here to
exclude $d=1$.

Suppose a one-letter chart exists.  Its good interval exhausts the unit
base and its return translation $\epsilon_n$ tends to zero.  Fix a closed
interval $I\subset(0,1)$ of length $\alpha>0$ and write $h_n$ for the
return time.  For all large $n$ let
\[
 E_n=\bigcup_{j=0}^{h_n-1}T^j x_n(I).
\]
Then $|E_n|\to p=\alpha\widetilde r_1>0$ and
$|TE_n\mathbin{\triangle}E_n|\le 2a_n$, since only the top and bottom
can contribute to the difference.  It follows that
$\mathbf 1_{E_n}\to p$ weak-star in $L^\infty$: every weak-star
limit is invariant, hence constant by ergodicity, and its integral is
prescribed.  This argument applies equally to partial towers.

Fix $K\ge1$.  For large $n$, the translates $I+k\epsilon_n$ for
$0\le k\le K$ all lie in the good interval.  For $y\in I$ and
$0\le j<h_n$,
\[
   T^{kh_n}T^j x_n(y)=T^j x_n(y+k\epsilon_n).
\]
Since $T^j$ is a translation there, the displacement on $E_n$ is at
most $a_n K|\epsilon_n|$.  Thus for a continuous function $g$ on
$[0,1]$, $g\circ T^{kh_n}-g$ tends to zero uniformly on $E_n$.
Approximating $f$ by $g$ costs at most $2\|f-g\|_2$ in the restricted
$L^2$ norm by invariance.  Consequently
\[
 \liminf_n\left\|\frac1K\sum_{k=1}^K U_T^{kh_n}f\right\|_2^2
 \ \ge\ \lim_n\int_{E_n}|f|^2=p .
\]
On expanding the square the diagonal contributes $1/K$, and every
off-diagonal term tends to zero by weak stability since $h_n\to\infty$.
Taking $K>1/p$ is a contradiction.

Thus $d\ge2$.  Every chart with $d$ letters is regular.  Indeed,
a reducible one would give a smaller chart by restriction to an
invariant block.  A tie after any finite strict right prefix would
also give a smaller chart by Lemma~\ref{lem:chart-operations}.
Indefinite strict right induction now gives regularity.

\subsection{Uniform bounds and the two-sided family}

Fix one chart with $d$ letters and denote its area by $m_0$.  On
all $d$-letter charts of this area use the normalized roof
$r=\widetilde r/m_0$.  Thus
\[
          \lambda^{\mathsf T}r=1,\qquad a_n h_n\longrightarrow m_0r .
\]
Choose a letter $i$ maximizing $\lambda_i r_i$, and induce on it.
This is a full induction by regularity.  Every new word begins with
$i$, so the new roof satisfies
$r'_I=\lambda_i(Ar)_I\ge\lambda_i r_i\ge 1/d$ for every $I$.

For any $c>0$ the set of $d$-letter charts of area $m_0$ with
$\min_i r_i\ge c$ is compact, including the clock functions in the
topology of pointwise convergence.  In fact, pass to a subsequence
with fixed orders, converging widths and converging clock functions;
the clock space is a countable product of compact metric spaces.
Where the limiting width is positive, $c\le r_i\le 1/\lambda_i$
allows a further subsequence with positive finite roof limits.
If a width vanished, Lemma~\ref{lem:chart-operations} would give a
chart on fewer than $d$ letters, possibly of a different area.  This
is exactly why $d$ was minimized before $m_0$ was fixed.  Hence all
widths survive and the same lemma realizes the limit with area $m_0$.

The family for $c=1/d$ is nonempty by the preceding induction.
Its widths have a common positive lower bound $\delta$, and its
roofs are bounded above by $1/\delta$.  We claim that inducing on
a maximizing letter takes a uniformly bounded number of elementary
steps.  Keep its interval as a union of consecutive current domain
intervals.  If anything remains outside it, make a Rauzy step at an
end with such a remainder.  The part removed lies in the outermost
domain interval: its length is the smaller of the two end lengths
in the rows.  The step may subdivide a surviving domain interval
but does not merge any, so the target remains a union of whole
intervals.  Left steps are the reflected right steps, modulo endpoints.

Every intermediate base has length at least $\delta$ in the starting
coordinates.  Its normalized roof entries are therefore at least
$\delta/d$, by the return formula and the fact that each word uses
at least one starting letter.  Compactness for $c=\delta/d$ supplies
a common positive lower bound $\delta'$ on all intermediate unit
widths.  Each step removes at least $\delta\delta'$ in the starting
coordinates.  This proves the claim and leaves only finitely many
possible lists of elementary moves, with their associated return words.

Iterate the maximizing-letter induction, recording the charts and
the finite lists of moves as arrows.  Center successively farther out
on this path and extract a limit on every finite window to obtain a
two-sided path.  All arrow relations persist in the limit.  Indeed,
each limiting chart is regular, so each finite list of elementary
comparisons remains strict, and the corresponding intervals and
translations vary continuously.  The maximizing inequality is closed;
in a tie for the maximum we retain the recorded choice.  The clock
relation persists coordinate by coordinate.  These same observations
apply on the entire shift orbit closure of the two-sided path.

This compact shift space carries an ergodic invariant probability
$\eta$: take a limit of orbit averages and then an ergodic component.
A state $X$ denotes a pointed path, with chart data
$(S_X,\lambda_X,r_X,\varphi_X)$ at its origin; $Y$ denotes its shift.
If $b$ is the reciprocal of the relative length of the selected
interval and $A$ is the arrow's word-count matrix, then
\[
 \lambda_X=b^{-1} A^{\mathsf T}\lambda_Y,\qquad
 r_Y=b^{-1}Ar_X,\qquad
 \varphi_Y(\ell)=\varphi_X(A^{\mathsf T}\ell).
\]
Since $d\ge2$, the selected width lies between $\delta$ and
$1-\delta$.  In particular $1<b_{\min}\le b\le b_{\max}<\infty$.
Write $X_0=X,X_1=Y,\ldots$ for the successive states and
$b_n=\prod_{j=0}^{n-1}b(X_j)$.  The return towers after $n$ arrows
partition the interval of $S_X$.  Each new word concatenates entire
old words, subdividing their levels, so these partitions refine.
The levels in tower $J$ have width $\lambda_{X_n,J}/b_n$; in
particular the mesh is at most $1/b_n$ and tends to zero.

\section{The clock, the characters and a norm estimate}\label{sec:clock}

Two sorts of equalities between return times will have different uses.
An integer combination of the original heights may be \emph{exactly}
zero on all sufficiently late charts. Or it may merely be zero
\emph{after rescaling and taking a limit}. The first relation is
appropriate for polynomial identities. The second identifies Fourier
indices that cannot be distinguished by physical time.

\subsection{Two lattices and the phase law}

Let $G_X=\mathbb Z^d$, with basis $g_i$ indexed by the letters at $X$.
The gain $[w]$ of a word is the sum of the basis vectors of its letters.
Write $r_X(a)=\sum_i r_{X,i}a_i$ for its time functional.
The map $D_X:G_Y\to G_X$ sends each new basis vector to the gain of its
return word. Its matrix is $A^{\mathsf T}$, so it is unimodular:
each elementary step adds one letter to another, up to relabeling.
Thus
\[
 r_X D_X=b\,r_Y,\qquad \varphi_Y=\varphi_X D_X.
\]
Write $D_n:G_{X_n}\to G_X$ for the analogous product. The subgroups
below are transported exactly by these maps.

At a fixed state suppress $X$. Let $L$ be the subgroup where
$\varphi$ is finite, $t=\varphi|_L$ and $N=\ker_{\mathbb Z}r$.
Put $L_*=\ker(t:L\to\mathbb Z)$. Then $L_*\subset L\subset N\subset G$.
Each subgroup is saturated, meaning that membership of a nonzero
multiple implies membership of the vector itself. Indeed for $L$ and
$L_*$ this follows by testing the integer heights of a realizing
sequence, and for $N$ it follows from linearity. Define
\begin{equation}\label{eq:lattice}
 \Delta=G/L_*,\qquad C=N/L_*,\qquad \Gamma=G/N.
 \qquad 0\longrightarrow C\longrightarrow\Delta
             \longrightarrow\Gamma\longrightarrow0 .
\end{equation}
We call $\Delta$ the full lattice and $\Gamma$ the time lattice.
Both carry $r$, but it is on $\Gamma$ that $r$ is injective.
The groups are free abelian of finite rank, so choose a splitting
$\Delta=C\oplus\Gamma$. There are only countably many integer
possibilities for this data. Membership conditions are measurable,
so the first available choices in fixed enumerations are measurable
as well. The ranks are constant almost surely by ergodicity.

For a free abelian group $M$, let $\widehat M$ be its torus of
unit-modulus characters. Draw $s\in\mathbb R/\mathbb Z$ with the
spectral probability $\sigma$ of the normalized vector on the chosen
ergodic component. On $L$ prescribe the character
$\ell\mapsto\exp(2\pi i s\,t(\ell))$ and extend it by Haar probability
on the coset of possible extensions to $G$. Call the resulting law
$\nu_X$. The character kills $L_*$, so it is a point $\theta=(z,\xi)$
of $\widehat\Delta=\widehat C\times\widehat\Gamma$. In these coordinates
\[
 d\nu_X(\theta)=d\rho_X(z)\,d\xi ,
\]
where $d\xi$ is Haar probability and $\rho_X$ is the marginal on
$\widehat C$. In an adapted basis of $C$, $\rho_X$ is a product of Haar
coordinates and at most one other atomless coordinate. In fact $L/L_*$
is primitive in $C$ and is either zero or cyclic, isomorphic to $t(L)$.
In the cyclic case the additional coordinate is a nonzero integer
multiple of $s$ modulo one and hence has no atoms.

\begin{lemma}[Polynomial uniqueness]\label{lem:polyunique}
A nonzero Laurent polynomial on $\Delta$ has zero set of $\nu_X$-measure
zero. In particular, agreement on any positive-measure subset determines
a rational function uniquely.
\end{lemma}
\begin{proof}
In one variable a nonzero Laurent polynomial has finitely many roots.
In several variables choose one nonzero coefficient polynomial when
expanding in the last variable. It vanishes on a null set by induction.
On every other fibre use the one-variable assertion and Fubini.
Clear denominators for rational functions.
\end{proof}

The dual map $Q_X:\widehat\Delta_X\to\widehat\Delta_Y$ is defined by
$Q_X\theta=\theta\circ D_X$. It transports $\nu_X$ to $\nu_Y$ by the
clock relation. It is a group isomorphism on the full tori. In the
chosen splittings its map on $z$ is independent of $\xi$, while its
map on $\xi$ at fixed $z$ can include a translation. That affine map
still preserves Haar probability. Write
\[
 \tau(X,\theta)=(Y,Q_X\theta),\qquad dm=d\eta(X)\,d\nu_X(\theta).
\]
This is an invertible probability-preserving system. We assume
ergodicity only for $\eta$, not for $m$.

\subsection{Prefix matrices}

We use the prefix form of the spectral cocycle of Bufetov and
Solomyak \cite[Definitions~3.1 and 4.1 in the preprint]{BS},
with characters written multiplicatively and with the sign fixed by
our Koopman convention. For twisted Rauzy--Veech matrices and their
Lyapunov exponents see also Rajabzadeh and Safaee \cite{RS1,RS2}.
We give the formulas since we need their coefficients on a quotient
lattice determined by the original return times.

If the return word of the new letter $I$ is $a_1\ldots a_s$, set
\begin{equation}\label{eq:prefix}
 B_X(\theta)_{Ii}=\sum_{j:a_j=i}
       \theta([a_1\ldots a_{j-1}]).
\end{equation}
We use the same notation for a gain and its image in a quotient.
The empty prefix contributes one. Rows are parents, columns are children.
For example, for the word $i\,j\,i\,i$ with $i\ne j$, write
$x=\theta(g_i)$ and $y=\theta(g_j)$. The four successive weights are
$1,x,xy,x^2y$. The $i$-column in this row is $1+xy+x^2y$ and the
$j$-column is $x$. The time of each weight is the sum of the heights
\emph{before} that letter.

Multiplication on columns implements substitution:
$B_{0,n}(\theta)$ is the product with $B_X(\theta)$ on the right
and each subsequent factor evaluated at the transported phase. Indeed,
the prefix of a child is the concatenation of the complete earlier
parent words and the prefix inside its own parent. Its monomial is
the product of those two weights. Thus \eqref{eq:prefix} holds for
arbitrarily long products. Every elementary matrix is Laurent
invertible: replacing a single letter by a two-letter word replaces
one row by a combination with a monomial unit on the replaced letter.
This also follows from the free-group calculation in
Section~\ref{sec:duality}.

\begin{lemma}
In every entry of $B_{0,n}$ on the full lattice, all coefficients are
zero or one. In a given row, distinct occurrences even have distinct
images of their prefix gains in $\Gamma$.
\end{lemma}
\begin{proof}
The time between two different starts, in their order in the word,
is a sum of strictly positive heights. Equal gains in either quotient
would give time difference zero.
\end{proof}

\subsection{Averaging in the original exchange}

Fix any state $X$ and a sequence of inducing intervals in $T$
realizing its chart in the sense of Definition~\ref{def:chart}.
Here the index $j$ refers to that sequence, while $n$ will refer to
the future of $X$ in the compact family. Write $a_j$ for the original
base width, $x_j(y)$ for its affine parametrization, and $h_j$ for
the original integer heights. Thus $a_j h_j\to m_0r_X$.

Choose $0<c_0<m_0\min_i r_{X,i}/2$, let $q_j=\lfloor c_0/a_j\rfloor$,
and fix a function $v\in C([0,1])$ with $\int f\overline v\ne0$. Choose $y_0$
interior to a limiting letter $I_0$. On all good branches use
\[
 H_j F(y)=\frac1{q_j}\sum_{l=0}^{q_j-1}
    \overline{v(T^l x_j(y_0))}\,F(T^l x_j(y)),
\]
and put the result equal to zero elsewhere. It is important that the
reference profile multiplying $F$ does not depend on $y$.
As the partial towers are disjoint, Cauchy--Schwarz gives
$\|H_j\|\le\|v\|_\infty/\sqrt{q_j a_j}$ for all large $j$.

For a compact subinterval $I$ of the interior of $I_0$, let $E_j$
be the first $q_j$ levels over $x_j(I)$. Their total measure tends to
$c_0|I|$, and $\mu(TE_j\triangle E_j)\le 2a_j|I|$.
Every weak-star accumulation point of their indicators is invariant,
and is therefore the constant $c_0|I|$ by ergodicity. At each such
level the reference point is within $a_j$ of every point of the
level: both start on the same translated branch. Uniform continuity
of $v$ and the bound on $q_ja_j$ now give
\[
 \int_I H_j f=\frac1{q_j a_j}\int_{E_j}f\overline v+o(1)
 \longrightarrow |I|\int f\overline v .
\]

\begin{proposition}\label{prop:local-map}
There is a bounded operator
$H:L^2(\nu_X)\to L^2([0,1),dy)$ such that
$\int_{I_0}H1\ne0$ and, for every $p\in L^2(\nu_X)$,
\[
 H(\theta(g_i)p)(y)=H(p)(S_Xy)\qquad\text{for a.e. }y\in I_i .
\]
\end{proposition}

\begin{proof}
Pass to one subsequence along which $H_jU_T^{\ell\cdot h_j}f$ converges
weakly for every $\ell\in G_X$. This uses boundedness, separability
and a diagonal argument. Define $H(\theta(\ell))$ by these limits,
initially on monomials and then by linearity. For every trigonometric
polynomial $p$ on the letter torus the spectral theorem gives
\[
 \lim_j\|p(U_T^{h_{j,1}},\ldots,U_T^{h_{j,d}})f\|^2
       =\int |p(\theta)|^2\,d\nu_X(\theta).
\]
Indeed a difference frequency $\ell$ produces the spectral moment
at $\ell\cdot h_j$. On $L$ this is eventually the moment at $t(\ell)$;
off $L$ it tends to zero by weak stability and unitarity. These are
precisely the expectations under the Haar extension defining $\nu_X$.
Weak lower semicontinuity of the norm proves boundedness and
well-definedness on polynomial classes. Density gives the extension.
Exhaust $I_0$ by compact subintervals in the preceding calculation to
obtain the assertion about $H1$.

On good points of letter $i$ whose return is also good, we have exactly
$H_jU_T^{h_{j,i}}F=(H_jF)\circ S_j$, where $S_j$ is the normalized
first-return map. To pass to the limit on a monomial, test on a compact
subinterval of $I_i$ whose image avoids the limiting cuts. Eventually
both points are good. After the change of variables by the return
translation, the translated tests converge strongly in $L^2$, while
the vectors being tested converge weakly. Such subintervals exhaust
the branch modulo a finite set of endpoints. Linearity and continuity
complete the proof.
\end{proof}

\subsection{The adjoint on tower indicators}

Return now to the hierarchy starting at $X$. Denote the level-$n$
bottom intervals by $A_{n,J}$. Define columns of functions on the phase
space by
\[
 k_i=H^*\mathbf1_{I_i},\qquad k_{n,J}=H^*\mathbf1_{A_{n,J}}.
\]
Then $k\ne0$ by Proposition~\ref{prop:local-map}. A level in tower $J$
preceded by a word of gain $p$ has the following property: the integral
of $H(q)$ over that level equals the integral of $H(\theta(p)q)$ over
the bottom. This follows by iterating the proposition along that fixed
itinerary. Taking adjoints shows that the indicator of the level is sent
to $\overline{\theta(p)}\,k_{n,J}$. Summing over all levels labeled $i$
and using $\sum_J |A_{n,J}|=1/b_n$ gives
\begin{equation}\label{eq:adjoint}
 k=B_{0,n}^* k_n,\qquad
 \int\|k_n\|^2\,d\nu_X\le\frac{\|H\|^2}{b_n}.
\end{equation}
The same $k$ works for every $n$. In particular we have not
taken a separate weak limit for each depth of induction. The estimate on the right follows
by applying the operator norm bound to each bottom indicator separately.
It is the reason that the square root of the time expansion appears
in the normalization below.

\section{Two matrix measures and a convolution identity}\label{sec:gram}

We now use the two orders of multiplication of a matrix with its adjoint.
The product $F_n^*F_n$ is indexed by the starting letters, whereas
$F_nF_n^*$ is indexed by the final letters. We will always express the
Fourier frequencies in the same coordinates as the indices of the
matrix. This convention accounts for the different support estimates.

\subsection{The normalized products do not vanish in mean}

Set $W_X=\operatorname{diag}(\lambda_X)$ and
\[
 F_n=b_n^{-1/2} W_{X_n}^{1/2}B_{0,n} W_X^{-1/2}.
\]
Intermediate width factors cancel, so the $F_n$ are products of $F_1$
along $\tau$. We use the Frobenius norm $\|M\|_{\rm F}^2=\operatorname{tr}(M^*M)$.
\begin{lemma}\label{lem:mass}
At fixed $(X,z)$, $\int\|F_n\|_{\rm F}^2\,d\xi=d$. In addition,
\[
             \liminf_{n\to\infty}\int\|F_n\|_{\rm F}\,dm>0 .
\]
\end{lemma}
\begin{proof}
All starts within a row have different $\Gamma$ gains. Haar integration
in $\xi$ thus removes their cross terms, for \emph{every} twist $z$.
The squared contribution of an occurrence in row $J$, column $i$, is
$\lambda_{X_n,J}/(b_n\lambda_{X,i})$. These numbers add to one in each
column since the levels partition $I_i$.

For the other direction, fix $X$ and the operator of
Proposition~\ref{prop:local-map}. Choose $\epsilon>0$ so that
$\nu_X\{\|k\|>\epsilon\}=\alpha>0$. By \eqref{eq:adjoint}, for
$M$ sufficiently large, $\nu_X\{\sqrt{b_n}\|k_n\|>M\}\le\alpha/2$
uniformly in $n$. On what remains of the first set one must have
$\|B_{0,n}\|_{\rm F}/\sqrt{b_n}\ge\epsilon/M$. Widths and their
reciprocals are uniformly bounded. Hence the phase integrals of
$\|F_n\|_{\rm F}$ have positive liminf at this state. Fatou's lemma
over $\eta$ gives the assertion. We have not needed a measurable choice
of the averaging operator as $X$ varies.
\end{proof}

\subsection{The forward measure counts pairs of starts}

Our Fourier convention on $\widehat\Gamma$ is that the coefficient at
$a$ is the integral against $\overline{\xi(a)}$. Thus a Laurent monomial
$\xi(a)$ has index $a$. Consider first the matrix polynomial on the
\emph{full} lattice
\[
 P_n=b_n^{-1}B_{0,n}^* W_{X_n}B_{0,n}.
\]
Its $ij$ coefficient at $a\in\Delta_X$ counts pairs of starts in the
same parent, first of type $i$ and second of type $j$, with second
prefix gain minus first prefix gain equal to $a$. Each pair is
weighted by the actual width of the parent bottom. A negative time
difference puts the second start earlier.

Let $r_{\min}=\min_i r_{X,i}$. If $|r_X(a)|\le R$, the intervening word
has at most $R/r_{\min}$ letters. This gives two facts.
\begin{enumerate}
\item Only finitely many gains in this slab can occur, uniformly in $n$.
In integral coordinates on $\Delta_X$, all gains that occur satisfy
\begin{equation}\label{eq:cone}
 \|a\|_\infty\le C_X |r_X(a)|,\qquad
 C_X=\max_i\|[g_i]\|_\infty/r_{\min},
\end{equation}
where $[g_i]$ denotes the image of $g_i$ in the quotient. This holds
because a difference of two prefixes of the same word is a sum of
letter gains all with the same sign.
\item Each coefficient converges to the length of the set of starting
points in $I_i$ realizing the specified pair along the orbit of $S_X$.
The only pairs omitted from $P_n$ cross a tower boundary. Their starting
points occupy at most $\lceil R/r_{\min}\rceil$ levels at the relevant
end of each tower, of total length at most $\lceil R/r_{\min}\rceil/b_n$.
For a fixed start and signed time there is at most one possible second
start, by positivity of heights.
\end{enumerate}
Call the full limiting coefficient array $K_X$.

Now evaluate the $C$ variables at $z$. Each resulting coefficient on
$\Gamma$ is a finite Laurent sum because lifting its index to $\Delta$
leaves the time unchanged. The positive measures $P_n(z,\xi)\,d\xi$
converge weak-star to a matrix measure $\mathcal K_{X,z}$: their masses
are bounded by the width bounds and Lemma~\ref{lem:mass}, and their
coefficients converge. In particular,
\[
 F_n^*F_n\,d\xi \ \longrightarrow\
 W_X^{-1/2}\mathcal K_{X,z}W_X^{-1/2}.
\]
Write $Q_X^*$ for pullback between the conditional tori at $z$ and its
image $z'$, using the actual affine Haar isomorphism. Splitting off
the first matrix gives, first for successive approximants and then
in the limit,
\begin{equation}\label{eq:forward}
 \mathcal K_{X,z}= b^{-1}B_X^*(Q_X^*\mathcal K_{Y,z'}) B_X .
\end{equation}

\subsection{The backward limit has a nonzero density}

The forward measures have a direct interpretation in terms of
an orbit of $S_X$. At the other end of the word we have no reason
to expect pointwise convergence. Instead we average over the past
of a fixed terminal state. The first-moment estimate in
Lemma~\ref{lem:mass} prevents the entire limiting mass from
concentrating on a Haar-null set.

At the output end use the positive densities
\[
 D^{(n)}=(F_n F_n^*)\circ\tau^{-n},\qquad
 D^{(n+1)}\circ\tau=F_1D^{(n)}F_1^*.
\]
Their traces integrate to $d$ in every conditional Haar fibre because
the fibre transport is an affine isomorphism. This bound gives weak-star
compactness of the Ces\`aro averages as families of measures in $\xi$.
For precision, choose measurable lattice bases, identifying tori of the
same rank. Test the entries against
$L^1(\eta\,\rho;C(\widehat\Gamma))$, where $\eta\,\rho$ denotes the
joint law of $(X,z)$ and the norm in a fibre is the supremum norm.
This is a separable test space. Positivity and the trace bound give
a bounded functional on it. A weak-star subsequential limit is a
measurable family of positive matrix measures: one can first take a
countable dense family of continuous fibre tests, use the scalar
$L^1$--$L^\infty$ duality in the base, and then use the Riesz
representation theorem on each fibre. The one-step matrices are
uniformly bounded on the real tori and continuous in phase, so transport
and multiplication preserve the test class.

The two end terms in the shifted Ces\`aro averages disappear. Thus
the limit has the displayed one-step covariance in the measure sense.
By disintegration its absolutely continuous part relative to $m$ is
the fibrewise absolutely continuous part relative to $d\xi$. The
phase maps preserve conditional Haar measure and the matrices are
invertible, so this part inherits the covariance. Write $J^g$ for
its positive semidefinite density. Iteration gives
\begin{equation}\label{eq:backgauged}
                 J^g\circ\tau^n=F_n J^g F_n^* .
\end{equation}

\begin{lemma}\label{lem:nonzero}
The matrix $J^g$ is nonzero on a set of positive $m$-measure.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:mass}, $\int\|F_n\|_{\rm F}\,dm\ge a>0$ for all
sufficiently large $n$. On $\{\|F_n\|_{\rm F}>M\}$ the contribution
to this integral is at most $d/M$. Choose $M>2d/a$. On the retained
set the integral of the square is at least $a^2/4$ by Cauchy--Schwarz.
Transport these truncated positive matrices $F_n F_n^*$ to the output
end and take the same Ces\`aro averages. They are bounded by $M^2$
in operator norm. Along a further subsequence their averages converge
weak-star in $L^\infty(m)$ to a positive density of trace integral
at least $a^2/4$. The measure it defines is dominated by the full
backward limit, as is seen by testing against nonnegative continuous
fibre tests and fixed vectors. It must therefore be dominated by the
absolutely continuous part of that limit.
\end{proof}

\subsection{Why the backward coefficients lie in a strip}

In an entry of $F_n F_n^*$ the two prefixes need not belong to
the same parent. Each prefix time is nonetheless between zero and
the length of its own parent. Expressing their difference in final
coordinates divides time by $b_n$, since $r_XD_n=b_n r_{X_n}$.
Consequently at the final state, now denoted by $X$, the coefficients
of $D^{(n)}$ are supported in the strip
\[
                 |r_X(a)|\le H_0,\qquad
 H_0=\sup_{X,i}r_{X,i}<\infty.
\]
Affine translation of a phase changes a coefficient by a unit scalar
only. The support restriction passes to the backward limit by testing
a fixed Fourier coefficient against arbitrary measurable base tests
on the set where its index lies outside the strip.

Passing this restriction to the absolutely continuous part requires
a little care: Fourier coefficients of two mutually singular measures
can cancel. At a fixed fibre, let $\mu$ denote the limit and let $T_s$
translate its phase by the character $a\mapsto\exp(2\pi i s r_X(a))$.
Choose a Schwartz function $h$ with $\widehat h=1$ on $[-H_0,H_0]$
and zero outside a slightly larger interval. Fourier uniqueness gives
\[
                 \mu=\int_{\mathbb R}h(s)T_s\mu\,ds .
\]
Initially read this identity against continuous tests. Translating it
by $t$ and comparing kernels gives
$\|T_t\mu-\mu\|_{\rm TV}\le\|\mu\|_{\rm TV}\|h(\cdot-t)-h\|_1$,
entry by entry. Thus the integral also exists in total variation norm.
The bounded linear projection taking the absolutely continuous part
commutes with these translations and hence with that integral.
For any index outside the original strip, choose the enlarged interval
small enough to exclude it. The corresponding coefficient of $J^g$
is zero.

Undo the width normalization by setting
$J_{X,z}=W_X^{-1/2}J^g_{X,z}W_X^{-1/2}$. Its coefficient array
$j_{X,z}$ has the same strip bound and \eqref{eq:backgauged} becomes
\begin{equation}\label{eq:back}
        Q_X^*J_{Y,z'}=b^{-1} B_X J_{X,z} B_X^* .
\end{equation}
In contrast with $K_X$, the array $j_{X,z}$ may have infinitely many
nonzero coefficients in the strip. We do not assume Laurent dependence
of this array on $z$.

\subsection{Pairing the two limits}

\begin{proposition}\label{prop:delta}
On an invariant set $\mathcal E$ of state--twist pairs $(X,z)$ with
positive conditional measure at almost every $X$, we can normalize $J$
by a positive scalar so that it still satisfies \eqref{eq:back} and
\begin{equation}\label{eq:delta}
 \sum_{a\in\Gamma}\operatorname{tr}\big(
   \widehat{\mathcal K}_{X,z}(a)\,j_{X,z}(u-a)\big)
                  =\mathbf1_{\{u=0\}} \qquad (u\in\Gamma).
\end{equation}
At each $u$ this is a finite sum.
\end{proposition}

\begin{proof}
At almost every $(X,z)$ take returns in the same lattice coordinates
for which $r_{X_n}\to r_X$ and $J^g_{X_n,z_n}\to J^g_{X,z}$ in
$L^1(\widehat\Gamma)$. This follows by Poincar\'e recurrence on the
state--twist space, applied to the inverse images of a countable basis
of balls in the indicated separable spaces and to the countably many
lattice markings. For $u\ne0$ put $u_n=D_n^{-1}u$ on the time lattices.
These indices escape every finite set along the returns. Otherwise a
fixed nonzero index along a subsequence would have limiting height
$r_X(u)/b_n\to0$, contradicting injectivity of $r_X$ on $\Gamma$.

Take the trace in \eqref{eq:backgauged} and then the coefficient at $u$.
To spell out the change of indices, on the fibre the $n$-step phase
map has the form $\xi\mapsto\gamma_n(\xi\circ D_n)$ for some
character $\gamma_n$ on the terminal time lattice. The pullback
of its monomial of index $w$ is $\gamma_n(w)\xi(D_n w)$.
Thus $w=u_n$ is the unique index giving $u$ at the source.
On the left we get a unit multiple of the returning trace coefficient at
$u_n$. For $u\ne0$ it tends to zero by $L^1$ recurrence and the
Riemann--Lebesgue lemma. At $u=0$ the limit is
$c(X,z)=\int\operatorname{tr}J^g_{X,z}\,d\xi$.
On the right use cyclicity to pair $F_n^*F_n$ with $J^g$. Only forward
indices with $|r_X(a)-r_X(u)|\le H_0$ can contribute. These belong to
one finite list for all $n$, by \eqref{eq:cone}. Pass to the limit
coefficientwise and move the two width factors onto $J^g$ inside the
trace. This gives \eqref{eq:delta} with right side
$c(X,z)\mathbf1_{\{u=0\}}$. No product of a possibly singular measure
with a mere $L^1$ density has been taken.

The scalar is invariant. To see the cancellation of normalizations,
write $K'$ and $J'$ for the pullbacks of $\mathcal K_{Y,z'}$ and
$J_{Y,z'}$. With products interpreted as coefficient convolutions,
\[
 \operatorname{tr}(\mathcal K_{X,z}J_{X,z})
 =b^{-1}\operatorname{tr}(B_X^*K'B_X J_{X,z})
 =\operatorname{tr}(K'J').
\]
Here we substitute \eqref{eq:forward} in the
coefficient convolution, cycle the finite Laurent factors inside the
trace, and apply \eqref{eq:back}. The result is the affine pullback of
the corresponding convolution at the next state. All rearrangements
in a given coefficient involve only finitely many terms by the two
support bounds. Its constant term therefore gives $c(X,z)=c(Y,z')$.
By Lemma~\ref{lem:nonzero}, $\mathcal E=\{c>0\}$ has positive measure.
The function $X\mapsto\rho_X(\mathcal E_X)$ is invariant under the base
shift, hence is a positive constant almost surely. Divide both $J$ and
$j$ by $c$ there and retain the same notation.
\end{proof}

\section{From a strip of frequencies to a rational line}\label{sec:boundary}

The convolution identity is infinite in two respects: it involves an
array at all lattice indices and holds over a family of twists.
We need a \emph{single finite} identity with polynomial coefficients
in all the variables. The key is to truncate the forward array $K_X$,
not the backward density. A bound on time alone gives finite support
for the former, but need not do so for the latter.

\subsection{Canceling the boundary before choosing a twist}

\begin{proposition}\label{prop:boundary}
For almost every state $X$ there is a Laurent matrix $P$ and a
nonzero scalar Laurent polynomial $q$, both on $\Delta_X$, such that
\begin{equation}\label{eq:relation}
          \operatorname{tr}\!\big(P(z,\xi)J_{X,z}(\xi)\big)
                      =q(z,\xi)
\end{equation}
for almost every $(z,\xi)$ with $z\in\mathcal E_X$ under the actual
conditional phase law.
\end{proposition}
\begin{proof}
Fix $X$ and use integral coordinates on $\Delta=\mathbb Z^k$,
where $k\ge1$ because the roof is positive. Write $r=r_X$ and $K=K_X$.
For large $R$ choose every shift $a\in\Delta$ with
$\|a\|_\infty\le\delta R$, where $\delta>0$ is so small that
$|r(a)|\le R/2$ for all these shifts. Let
\[
              P_a(v)=\mathbf1_{\{|r(v)|\le R\}}K(v-a).
\]
These are finite coefficient arrays. By \eqref{eq:cone}, their
supports satisfy $\|v\|_\infty\le(\delta+3C_X/2)R$.

We look for coefficients $c_a$, not all zero, annihilating every matrix
entry of the sum $\sum_a c_a P_a$ on the two boundary layers
\[
                       R-2H_0\le |r(v)|\le R .
\]
There are at least a constant times $R^k$ unknowns. The number of
constraints is at most a constant times $R^{k-1}$: fix all coordinates
of $v$ except one with nonzero coefficient in $r$. The boundary
condition leaves only a bounded number of integers for that coordinate,
independently of $R$ and of the fixed coordinates. Multiply by $d^2$
for the matrix entries. Thus a nonzero solution exists for large $R$.
For $k=1$ the same argument simply says that there are boundedly many
boundary sites.

\begin{figure}[htbp]
\centering
\begingroup
\setlength{\unitlength}{.0025\linewidth}
\begin{picture}(400,85)
\small
\put(20,49){\color{sand}\rule{.9\linewidth}{17\unitlength}}
\put(76,49){\color{pale}\rule{.62\linewidth}{17\unitlength}}
\put(20,49){\line(1,0){360}}
\multiput(20,47)(304,0){2}{\line(0,1){20}}
\multiput(76,47)(304,0){2}{\line(0,1){20}}
\put(48,58){\makebox(0,0){zero}}
\put(352,58){\makebox(0,0){zero}}
\put(200,58){\makebox(0,0){\textit{retained coefficients}}}
\put(48,76){\makebox(0,0){$2H_0$}}
\put(352,76){\makebox(0,0){$2H_0$}}
\put(20,38){\makebox(0,0){$-R$}}
\put(380,38){\makebox(0,0){$R$}}
\put(200,38){\makebox(0,0){$0$}}
\put(48,20){\line(1,0){304}}
\multiput(48,17)(304,0){2}{\line(0,1){6}}
\put(48,7){\makebox(0,0){$-R+H_0$}}
\put(352,7){\makebox(0,0){$R-H_0$}}
\put(200,10){\makebox(0,0){\footnotesize output unaffected by the cutoff}}
\end{picture}
\endgroup
\caption{The cutoff in the time direction. A coefficient at time $s$
uses only forward inputs within $H_0$ of $s$. The inner region therefore
keeps the original identity. Outside it, every possible retained input lies
in a boundary layer whose coefficients have been canceled.}
\label{fig:boundary}
\end{figure}

Denote by $P$ the matrix polynomial of the resulting finite array,
and put $q(\theta)=\sum_a c_a\theta(a)$. The shifts are distinct in
$\Delta$, so $q$ is not the zero polynomial. Now, and only now,
specialize the $C$ variables to $z\in\mathcal E_X$ where
\eqref{eq:delta} holds. Several shifts may have the same projected
index on $\Gamma$. Their weights simply add, with their respective
$z$-factors. Since $r$ kills $C$, truncation has made the same decision
for every lift of each time index.

Consider the trace convolution with $j$ at $u\in\Gamma$.
If $|r(u)|\le R-H_0$, any contributing input $v$ satisfies
$|r(v)|\le R$. The cutoff has made no change, so by
\eqref{eq:delta} the output is the coefficient of $q(z,\cdot)$.
If $|r(u)|>R-H_0$, every retained input that could contribute
satisfies $|r(v)|>R-2H_0$. Its coefficient vanishes by the boundary
conditions. The coefficient of $q(z,\cdot)$ also vanishes here since
the shifts have $|r(a)|\le R/2$ and we have taken $R>4H_0+4$.
We have proved equality of all Fourier coefficients. Both sides of
\eqref{eq:relation} are now integrable functions, so Fourier uniqueness
concludes the proof.
\end{proof}

\subsection{The quotient and the direction of its multiplier}

For clarity, a \emph{subquotient} means $V/U$ for invariant subspaces
$U\subset V$ in an ambient space. A one-dimensional subquotient need
not be an invariant line in the ambient space. For example, the upper triangular
unipotent matrix with off-diagonal entry $1$ preserves the first
coordinate axis and acts trivially on the quotient by that axis.
There is no invariant line complementary to the axis. Thus an argument
that chooses an invariant representative of a quotient without further
work would fail even in dimension two.

Let $\mathbb K_X=\operatorname{Frac}\mathbb C[\Delta_X]$ be the
fraction field of the full Laurent ring. At the next state scalars are
identified by the pullback $Q_X^*$, an invertible monomial substitution.
For $P\in\operatorname{Mat}_d(\mathbb K_X)$ impose the following
condition: $\operatorname{tr}(P J_{X,z})$ agrees almost everywhere on
the good twists and their Haar fibres with a rational function $q$
in the full variables. Let $V_X$ be the space of such $P$, and $U_X$
the subspace corresponding to $q=0$. By Lemma~\ref{lem:polyunique}
all denominators are nonzero almost everywhere and $q$ is unique.
These are vector spaces over $\mathbb K_X$; the map $P\mapsto q$ is
linear and has nonzero image by Proposition~\ref{prop:boundary}.
Thus $V_X/U_X$ is identified with the scalar field itself.

These spaces can be chosen measurably. Clear denominators, and in each
successive finite box of monomials write \eqref{eq:relation} for the
unknown coefficients of $P,q$. The nullspace of the Gram matrix of the
resulting scalar coefficient functions, integrated on the good set with
weight $(1+\|J_{X,z}(\xi)\|_{\rm F})^{-2}$ against $\nu_X$, is exactly
the space of solutions in this box. The entries are finite and measurable.
Use measurable row reduction in each box and retain the first independent
vectors over $\mathbb K_X$ across boxes. This also chooses a class mapping
to $1$ by dividing a representative by its nonzero image.

Transport the test matrices by
\[
          Q_X^*P_Y=(B_X^*)^{-1} P_X B_X^{-1}.
\]
Equation~\eqref{eq:back} gives
$\operatorname{tr}((Q_X^*P_Y)(Q_X^*J_{Y,z'}))
=b^{-1}\operatorname{tr}(P_XJ_{X,z})$.
The inverse inclusion follows by reversing this calculation, since
the good set is invariant. Hence the multiplier on the quotient,
in the indicated frame, is $b^{-1}$.

Use the bilinear pairing $(P,M)\mapsto\operatorname{tr}(PM)$.
The dual line $U_X^\perp/V_X^\perp$ has multiplier $b$ for the action
\begin{equation}\label{eq:tensor}
                  Q_X^*M_Y=B_X M_X B_X^* .
\end{equation}
If $E$ denotes the raw column action $B_X$ and $\bar E$ the same
action evaluated at inverse characters, \eqref{eq:tensor} is the
action on $E\otimes\bar E$: on a pure tensor $vw^{\mathsf T}$ the two
column factors are transformed by $B_X$ and $\bar B_X$ respectively.
Here $B_X^*$ is transpose with inversion of characters; the original
coefficients are integers. We have obtained an expanding line
\emph{subquotient} of this tensor representation over $\mathbb K_X$.

\section{Surface duality for the prefix matrices}\label{sec:duality}

Write $E$ for the raw prefix representation, with transport $B_X(Z)$
over $\mathbb{K}_X=\operatorname{Frac}\mathbb{C}[\Delta_X]$. Two
operations on it play different roles. The transport on $\bar E$ is
$B_X(Z^{-1})$: invert every character, which for these integer
coefficients gives entrywise conjugation on the compact torus. The
transport on the \emph{linear dual} $E^\vee$ is $B_X(Z)^{-t}$, the
inverse transpose. Thus the line of Section~\ref{sec:boundary} lies
as a subquotient in
\[
 E\otimes\bar E
   \simeq \operatorname{Hom}((\bar E)^\vee,E).
\]
Indeed, $u\otimes v$ corresponds to $uv^t$, and the action on these
matrices is $M\mapsto B_X M B_X^*$. We know the coefficients of long
products on $E$; we have no such estimate for inverse transposes.
We will instead find filtrations of the two arguments of
$\operatorname{Hom}$ with the same middle quotient and particularly
simple outer quotients. All filtrations and identifications will be
over the rational fields, measurable in the state and preserved by
transport after the prescribed scalar substitution.

For comparison, \cite[\S3]{RS2} constructs invariant structures for
the twisted cocycle over a torus extension of Rauzy--Veech induction.
Here we need a pairing over the field of rational functions, including
when some boundary characters become identically trivial after
imposing the exact return-time relations. We give a topological
construction that also records the action on these boundary terms.

\subsection{Return words as based maps of oriented surfaces}

Read the domain (top) and image (bottom) orders from left to right,
denoting them by $t_1,\ldots,t_d$ and $s_1,\ldots,s_d$. At a vertex
$v$ take one oriented loop $e_i$ for each label. Thicken this graph,
called a rose, to a vertex disc with untwisted bands, using the cyclic
order
\[
   e_{t_1},\ldots,e_{t_d},\bar e_{s_d},\ldots,\bar e_{s_1}.
\]
Here the ends of a band are outgoing and incoming, respectively;
on paths a bar denotes reversal. The resulting compact connected
oriented surface $M_X$ has nonempty boundary and retracts onto the
rose. The loops freely generate its fundamental group based at $v$.

\begin{lemma}\label{lem:based-slide}
For an arrow $X\to Y$ there is an orientation-preserving based
homeomorphism $f:M_Y\to M_X$ taking each new generator $e_I$ on
fundamental groups to its chronological return word $W_I$ in the old
generators.
\end{lemma}

\begin{proof}
First consider a right move. Denote the last top and bottom letters
by $a,b$, also writing the letters for the corresponding edges.
They are distinct. If the top wins, move $b$ just after $a$ in the
bottom order. The image of $b$ is the deleted strip in the domain
of $a$, so the new $b$ has word $ba$. If the bottom wins, move $a$
just after $b$ in the top order. The final part of the domain of $b$
maps to the removed domain of $a$; that part is now named $a$ and
again has word $ba$. All remaining words have one letter.

Expand the vertex by replacing the adjacent pair $(a,\bar b)$
at $v$ by an edge $h:v\to w$, giving $w$ the cyclic order
$(a,\bar b,\bar h)$. Thus $a:w\to v$ and $b:v\to w$.
Contracting $h$ gives the old rose. Contracting any one of the three
edges between the vertices preserves the oriented thickening: the two
discs and the contracting band form a single disc. Keep the basepoint
in the $v$ disc. Within the merged disc paths between prescribed
points are unique up to homotopy relative to their ends, so reading
based loops amounts exactly to deleting the contracted edge and its
reverse.

\emph{Top win.} Contract $a$ and name $h$ the new $a$. The position
of $\bar a$ at $v$ is replaced by $(\bar b,\bar h)$, which gives the
required reversed bottom order. The based loops $ha,ba$ read as
$a,b$ in the new rose and as $a,ba$ in the old one.

\emph{Bottom win.} Contract $b$ and name $\bar h$ the new $b$. The
position of $b$ at $v$ is replaced by $(\bar h,a)$, while $h$ now
represents the incoming end of the last bottom letter. The based
loops $b\bar h,ba$ read as $b,a$ in the new rose and as $b,ba$ in the
old one. In both cases every unaffected loop stays at $v$.

For a left move reflect the interval, reversing both orders. This
reverses the cyclic order on \emph{both} roses, so the map between
the original thickenings still preserves orientation. Equivalently,
with $a,b$ now the first letters, the adjacent pair across the cyclic
cut is $(\bar b,a)$ and the order at $w$ is $(\bar b,a,\bar h)$.
The respective replacements above become $(\bar h,\bar b)$ at
$\bar a$ and $(a,\bar h)$ at $b$. The loser is inserted just
\emph{before} the winner in the changed order. Reflection does not
reverse time, so the two-letter word is still $ba$.
Relabelling just renames bands. Composition substitutes the based
words exactly, with no unspecified conjugations.
\end{proof}

\subsection{The prefix matrix is pullback on cochains}

For a based loop $g$, let $[g]$ be its image under abelianization
to $G_X$ followed by projection to $\Delta_X$ as in
Section~\ref{sec:clock}. Use the character
\[
  \chi_X:\pi_1(M_X,v)\longrightarrow\mathbb{K}_X^\times,
  \qquad \chi_X(g)=Z^{[g]}.
\]
The abelianization of $f_*$ is the gain map $D:G_Y\to G_X$.
Since $D$ identifies the subgroups divided out, it induces the
isomorphism of the quotient lattices. In particular
\[
 Q_X^*\chi_Y(g)=\chi_X(f_*g) \qquad (g\in\pi_1(M_Y,v)).
\]
In comparing consecutive fibres we henceforth identify scalars by
$Q_X^*:\mathbb{K}_Y\to\mathbb{K}_X$. This uses the full lattice,
without specializing the twist.

On the universal cover use cochains with
$c(g\widetilde e)=\chi_X(g)c(\widetilde e)$. Choose a lift of the
vertex and evaluate on edges starting there. The cellular cochain
complex of the rose is
\[
   \mathbb{K}_X \xrightarrow{\ d_X^0\ } \mathbb{K}_X^d,
   \qquad d_X^0 u=\big((\chi_X(e_i)-1)u\big)_i .
\]
Integrating a degree-one cochain along lifted words gives
\[
 c(uv)=c(u)+\chi_X(u)c(v),\qquad
 c(u^{-1})=-\chi_X(u)^{-1}c(u).
\]
In particular cancellation of adjacent inverse letters does not
alter the value. Represent the based map on the roses by its edge
words. For $W_I=a_1\cdots a_s$, its pullback has coordinate
\[
  c(W_I)=\sum_{k=1}^s Z^{[a_1\cdots a_{k-1}]}c(e_{a_k})
         = (B_X c)_I .
\]
The inverse based map likewise gives a Laurent inverse. The forward
products have coefficients in $\{0,1\}$ because distinct starting
positions in a word have strictly increasing physical heights, and
height factors through $\Delta_X$. This needs no injectivity of
height on that lattice.

Pullback in degree zero is the identity, so $B_Xd_X^0=d_Y^0$
under the scalar identification. Each letter has positive height,
hence nonzero gain in $\Delta_X$. Thus $\chi_X$ is nontrivial and
$d_X^0$ is injective. Its image, in the frame $d_X^0(1)$, is the
trivial line $\mathbf{1}$. Since there are no two-cells in the rose,
the quotient of $E_X$ by this line is $H^1(M_X;\chi_X)$.
Replacing $\chi_X$ by $\chi_X^{-1}$ gives the corresponding
description of $\bar E_X$.

\subsection{Boundary coordinates}

Suppress the state subscript and put
\[
 D_\chi=H^1(M;\chi),\qquad R_\chi=H^1(\partial M;\chi).
\]
For each boundary circle choose a connecting path from $v$ and let
$p_j$ be the resulting based loop around it in the boundary
orientation. Its circle complex has differential multiplication by
$\chi(p_j)-1$. If this is nonzero it is invertible in $\mathbb K$,
even if it vanishes at particular phases. Otherwise the circle gives
one coordinate of $R_\chi$, and restriction in this coordinate is
$c\mapsto c(p_j)$. Indeed a coboundary has value
$(\chi(p_j)-1)u=0$ there.

The homeomorphism permutes oriented boundary circles, so with the
chosen paths $f_*(p'_j)=g_jp_{\sigma(j)}g_j^{-1}$ for some old
based loops $g_j$. This preserves the test for trivial holonomy.
For each contributing circle the word rules give
\[
 c(g_jp_{\sigma(j)}g_j^{-1})
    = (1-\chi(p_{\sigma(j)}))c(g_j)+\chi(g_j)c(p_{\sigma(j)})
    = \chi(g_j)c(p_{\sigma(j)}).
\]
Thus transport on $R_\chi$ has one Laurent monomial in each row
and column and zeros elsewhere. This property survives inversion
of characters, linear duality and arbitrary iteration, because the
full phase substitutions take monomials to monomials.

\subsection{The common middle quotient}

Let $A_\chi=H^1(M,\partial M;\chi)$ and let $i_\chi:A_\chi\to
D_\chi$ forget the relative condition. By exactness, the
\emph{parabolic image} is
\[
 C_\chi:=\operatorname{im}i_\chi
       =\ker(D_\chi\longrightarrow R_\chi).
\]
Here $C_\chi$ is a cohomology space, not the twist lattice $C$.

\begin{lemma}\label{lem:parabolic-pairing}
Restriction $D_\chi\to R_\chi$ is surjective, and there is a
transport-preserving isomorphism
$C_\chi\simeq(C_{\chi^{-1}})^\vee$.
\end{lemma}

\begin{proof}
Lefschetz duality with local coefficients
\cite[Theorem~2.2]{PL} identifies $H^k(M,\partial M;\chi)$
by cap product with $H_{2-k}(M;\chi)$. The latter is dual over
$\mathbb K$ to $H^{2-k}(M;\chi^{-1})$: dualize the finite cellular
chain complex, noting that the invariant evaluation of a fibre
and its dual pairs the scalars $\chi(g)$ and $\chi(g)^{-1}$.
For $k=2$ the latter cohomology is zero by nontriviality of the
character. The long exact sequence of the pair now gives the
asserted surjectivity.

For $k=1$ the same duality, by cup--cap adjunction, gives the perfect
bilinear pairing
\[
 A_\chi\times D_{\chi^{-1}}\longrightarrow\mathbb K,\qquad
 \langle u,v\rangle_\chi
    =\langle u\smile v,[M,\partial M]\rangle.
\]
One must still pass to the two images: neither forgetful map need
be injective. For $u\in A_\chi$ and $w\in A_{\chi^{-1}}$, naturality
with respect to forgetting the relative condition and graded
commutativity give
\[
  \langle u,i_{\chi^{-1}}w\rangle_\chi
       =-\langle w,i_\chi u\rangle_{\chi^{-1}} .
\]
The left side depends only on $i_{\chi^{-1}}w$ in the second
argument, and the right side only on $i_\chi u$ in the first.
The resulting pairing on the images is perfect: vanishing for
every $w$ forces $i_\chi u=0$ by the right side, and vanishing for
every $u$ forces $i_{\chi^{-1}}w=0$ by the left. It is preserved
by pullback since the coefficient systems cancel in the cup product
and the homeomorphisms preserve the relative fundamental class.
\end{proof}

All constructions are measurable over the rational fields.
Choose paths, triangulations and lifts once for each labelled rose.
Incidence and cup product computations in the triangulation use
only finite sums and products of local transport monomials. Passing
to the rose uses evaluation on paths. The markings, lattice bases
and integer maps have countably many possibilities; kernels, quotient
frames and the matrix of the induced pairing can then be obtained by
field elimination with fixed pivot rules.

To collect the results, filter $E$ by the coboundary line and the
preimage of $C_\chi$ under $E\to D_\chi$. Apply the same construction
to $\bar E$ and take annihilators in reverse order. The successive
quotients, omitting zero spaces, are
\[
 \begin{array}{c|ccc}
      & \text{first} & \text{second} & \text{third}\\ \hline
  E & \mathbf{1} & C_\chi & R_\chi\\
  (\bar E)^\vee & (R_{\chi^{-1}})^\vee & C_\chi & \mathbf{1}.
 \end{array}
\]
In particular the middle term in \emph{both} rows can be realized
as a subquotient of the forward prefix representation. The outer
terms are monomial permutation representations, including the
trivial line. Section~\ref{sec:algebra} will use this information
without assuming either filtration splits.

\section{Rational flags and finite Laurent coefficients}\label{sec:algebra}

We have obtained a line as a \emph{subquotient} of a tensor product.
To compare coefficients we need a map between two factors, and
tensor--Hom adjunction would give such a map if the line were a
\emph{subobject}.  We bridge this gap by first passing to simple
factors.  The key is that a tensor product of two simple objects in
our setting admits invariant complements.  We prove this using only
ergodicity of the state process.

The two main steps are independent. Proposition~\ref{prop:flag-split}
is a splitting statement about rational families of flags. Its proof
uses no Lyapunov exponents and needs no ergodicity of the action on
the phase torus. Proposition~\ref{prop:finite-coefficient} concerns
coefficients of Laurent polynomials; it is here that a finite set of
coefficients, as opposed to a bounded set, is decisive.

\subsection{Rational cocycles}

For this section let $(\Omega,\mu,S)$ be an invertible ergodic
probability system.  Write $x$ for a state and $u$ for the entire
tuple of variables of a complex torus $(\mathbb C^\times)^k$.
In the application these are coordinates on the full character
torus of $\Delta_X$, not just the twist coordinates.  In lattice
bases the fields are $K_x=\mathbb C(u_1,\ldots,u_k)$, identified
from one step to the next by pullback under $u\mapsto Q_xu$.
For now $Q_x$ may be a unimodular monomial substitution followed
by translation by a point of the compact torus.

An object of rank $s$ is given in frames by invertible matrices
$A_x(u)$ over $K_x$, acting on columns from $(x,u)$ to
$(Sx,Q_xu)$.  All data are measurable in $x$: for rational
functions this means that on a countable measurable partition we
have finite lists of numerator and denominator monomials with
measurable coefficients.  We impose no uniform degree bound.
Invariance of a family of subspaces $M$ means
\[
 A_x(u)M_x(u)=M_{Sx}(Q_xu).
\]
Likewise, a morphism $P$ from $A$ to $A'$ satisfies
$A'_x(u)P_x(u)=P_{Sx}(Q_xu)A_x(u)$.  These are rational identities
for almost every $x$.  They can be iterated on a common invariant
conull set.  Gaussian elimination with a fixed pivot order is
measurable: testing a rational function for zero requires only
testing the coefficients of its numerator.  Thus one can take
kernels, intersections, images and quotients, and choose frames
and lifts, in this category.

By ergodicity every invariant rank is constant almost surely.  A
nonzero object is \emph{simple} if it has no nonzero proper
subobject.  Repeatedly choosing a nonzero subobject of least rank
and passing to the quotient gives a finite filtration with simple
successive quotients.  Simplicity is preserved by linear duality
(take annihilators) and by tensoring with a line (tensor back with
its dual).

\subsection{From complex flags to rational families}

We record how a construction at ordinary complex points can yield
rational data over the base.  A set is \emph{constructible} if,
in finitely many affine charts, it is described by finite Boolean
combinations of polynomial equalities.  This applies in particular
to spaces of subspaces and flags: use frames with a specified
invertible minor reduced to the identity, and express inclusions
by rank conditions.

\begin{lemma}\label{lem:flag-charts}
Applying finitely many existential or universal quantifiers over
complex coordinates preserves constructibility.  A single-valued
map with constructible graph is
given on a finite constructible partition by rational formulas
whose denominators do not vanish on their pieces.
\end{lemma}

\begin{proof}
To eliminate one existentially quantified variable $t$, take
finite unions of systems
\[
 f_1(a,t)=\cdots=f_h(a,t)=0,\qquad g(a,t)\ne 0,
\]
where the product $g$ combines all the inequations and $a$ denotes
the remaining coordinates.  Partition according to which
polynomials in $t$ vanish identically and the degrees of the others.
If $g$ vanishes identically there is no solution; if all the $f_i$
vanish identically and $g$ does not, the solution set is cofinite.
Otherwise compute the monic greatest common divisor $d$ of the
nonzero $f_i$.  The Euclidean algorithm takes only finitely many
branches, by testing degrees of successive remainders, and on each
branch its coefficients are rational functions of $a$ with nonzero
denominators.  In characteristic zero the distinct common roots
are the roots of $e=d/\gcd(d,d')$.  The allowed roots are those of
$e/\gcd(e,g)$, so existence is a degree test.  Iteration and
complementation handle the other quantifiers.

For the second assertion, first distinguish target charts by taking
the first one containing the value, a constructible test by the
first assertion.  Project the graph onto the input and one output
coordinate.  Each nonempty system in the preceding calculation now
has just one allowed root, so the last polynomial is linear and its
root is rational in the input.  Taking the first nonempty system
for each coordinate and refining the partitions proves the claim.
\end{proof}

Here and below \emph{generic} means on a nonempty Zariski open
subset of the complex torus.  A constructible set in the torus
either contains such an open set or is contained in the zero set
of a nonzero Laurent polynomial.  Indeed, write it as a finite
union of conjunctions of equalities and inequations.  A nonempty
conjunction with no nontrivial equality contains an open set; in
the other case take the product of one nontrivial equality from
each nonempty conjunction.  Such a zero set has Haar measure zero
on the compact torus, by induction using one-variable root counting
and Fubini.

Suppose $y_x(u)$ is a measurable rational flag and its values lie
generically in a locus partitioned into countably many
constructible pieces.  For each such $x$ exactly one piece has
generic preimage: two nonempty open sets intersect, and countably
many nongeneric preimages cannot cover a set of full Haar measure.
The generic piece is measurable in $x$, since after substitution
each equality is tested for identity by clearing denominators and
checking finitely many coefficients.  Therefore any construction
with constructible graph on each piece gives, by
Lemma~\ref{lem:flag-charts}, a measurable rational family.  If the
construction is equivariant for changes of frames, the family
obeys the transport law: restrict to the common open set where
both formulas and the change of frames are defined, pulling back
the second formula by $Q_x$.  Equality there is a rational identity.
Haar measure here serves only to select a generic piece; we have
made no change to the phase law in the preceding sections.

\subsection{Splitting a flag in a tensor product}

\begin{proposition}\label{prop:flag-split}
Let $\mathcal P,\mathcal R$ be simple rational cocycles.  If
$U\subset V\subset \mathcal P\otimes\mathcal R$ are invariant
rational subspaces, there is an invariant rational complement of
$U$ in $V$.
\end{proposition}

\begin{proof}
Choose complex model spaces $P_0,R_0$ in the two frames and put
\[
 G=\mathrm{GL}(P_0)\times\mathrm{GL}(R_0),\qquad
 D=P_0\otimes R_0,\qquad M=P_0\oplus R_0 .
\]
The group acts on $D$ by tensor product and faithfully on $M$ by
block diagonal matrices.  Let $Y$ be the variety of flags
$y=(U_y\subset V_y)$ of the given dimensions in $D$.  Our flag
$y_x(u)$ is transported by a rational element of $G$.  Its values
need not lie in a single $G$-orbit.

\smallskip
\noindent\emph{Step 1: A test on the two simple factors.}
Let $H_y=\{g\in G:gy=y\}$ be the stabilizer, an algebraic subgroup
since preservation of both subspaces is a polynomial condition.  Let
$A_y\subset\operatorname{End}(M)$ be the complex linear span of
$H_y$.  It is a unital associative algebra since $H_y$ is a
group.  Form the trace radical
\[
 I_y=\{a\in A_y:\operatorname{tr}_M(ab)=0
                         \text{ for every } b\in A_y\}.
\]
This is a two-sided ideal by cyclicity of trace.  Each $a\in I_y$
is nilpotent: taking $b=1,a,\ldots,a^{\dim M-1}$ gives zero for
all the power sums needed in Newton's identities, so its
characteristic polynomial is $t^{\dim M}$.

The common kernel of $I_y$ on each of $P_0,R_0$ is nonzero.
Indeed, in either space choose a minimal nonzero $A_y$-invariant
subspace $Z$.  For $0\ne v\in Z$, the space $I_yv$ is invariant
and contained in $Z$.  If it were $Z$, some $a\in I_y$ would
satisfy $av=v$, contradicting nilpotence.  Thus $I_yZ=0$.

Both common kernels are constructible functions of the flag.
For instance membership in $A_y$ is expressed by a linear
combination of at most $(\dim M)^2$ stabilizer matrices; all other
conditions, including equality to the common kernel, use only
finite quantification as in Lemma~\ref{lem:flag-charts}.
Conjugation by $g$ carries $I_y$ to $I_{gy}$, so the kernels are
equivariant.  Evaluating at $y_x(u)$ gives nonzero rational
subobjects of the two simple factors.  Each must be the whole
factor.  Since $I_y$ acts on their direct sum, we have proved
\[
 I_{y_x(u)}=0\qquad\text{generically in }u
                  \text{ for almost every }x .
\]

\smallskip
\noindent\emph{Step 2: Splitting at one complex flag.}
On the invariant constructible set $Y_*=\{y:I_y=0\}$, the
identity component $H_y^\circ$ is reductive.  Here is the
argument.  Its unipotent radical $N$ is the largest connected
normal unipotent algebraic subgroup of $H_y^\circ$, so it is
normal even in $H_y$.  Consider any simple factor $Z$ of an
$H_y$-composition series of $M$.  Every $n\in N$ acts unipotently
on $Z$, since it does so on $M$.  The $N$-fixed space on $Z$ is
nonzero: in the algebra spanned on $Z$ by $N$, each $n-1$ belongs
to the trace radical, because
$\operatorname{tr}_Z(nm)=\dim Z=\operatorname{tr}_Z(m)$ for
$m\in N$.  The common-kernel argument of Step~1 applies to this
algebra as well.  Normality makes the fixed space $H_y$-invariant,
so it equals $Z$.

Thus $n-1$ lowers the composition filtration of $M$, whereas every
$b\in A_y$ preserves it.  It follows that $(n-1)b$ has trace zero,
so $n-1\in I_y=0$.  Faithfulness on $M$ gives $N=1$, as claimed.
Over $\mathbb C$, reductivity of the identity component implies
complete reducibility of every finite-dimensional algebraic
representation of $H_y$, including for a disconnected group
\cite[Corollary~22.43]{Milne}.  Applying this to $V_y$ gives an
$H_y$-equivariant retraction $V_y\to U_y$, that is, a linear map
restricting to the identity on $U_y$.

\smallskip
\noindent\emph{Step 3: Equivariance as the flag varies.}
First choose one such retraction $\pi_p$ at each $p\in Y_*$
constructibly, without demanding equivariance in $p$.  In flag
charts the identity on $U_p$ and commutation with each $h\in H_p$
are affine linear conditions on the entries of $\pi_p$.  Even
though there can be infinitely many equations, their augmented
rows span a space of dimension at most the number of unknowns
plus one.  This span has constructible graph by the same bounded
linear-combination test as for $A_y$.  Use its reduced row echelon
basis and set free variables to zero.  Consistency follows from
Step~2.

To make the choice equivariant we shall mark a finite nonempty
set of points of each orbit, the same set for every flag on that
orbit.  In the finite affine charts of $Y$, enumerate all slices
obtained by prescribing values in $\mathbb Q(i)$ to any subset
of the coordinates, including the empty subset.  Every orbit
$Gy$ meets some slice in a finite nonempty set.  Indeed, start in
a chart meeting the orbit.  The intersection is constructible,
since membership can be written as $p=gy$ for some $g\in G$.
Inspect the coordinates in turn.  The projection of the current
set on one coordinate is constructible in $\mathbb C$, hence
finite or cofinite.  Leave a finite projection alone; for a
cofinite one, fix that coordinate at a value of $\mathbb Q(i)$
in the projection.  The set stays nonempty, and earlier projections
remain finite.  At the end it is contained in a finite product of
finite sets.

Enumerate pairs of a slice and an integer $m\ge1$.  Use the first
pair for which the orbit meets the slice in exactly $m$ points.
For a fixed pair the test is constructible: quantify over $m$
distinct points and exclude an additional one.  Taking the first
successful pair thus gives a countable partition into invariant
constructible pieces.  Denote the marked points by $p_1,\ldots,p_m$
in any order.  Choose $g_i p_i=y$ and set, using the action on $D$,
\[
 \Pi_y=\frac1m\sum_{i=1}^m g_i\pi_{p_i}g_i^{-1}:V_y\longrightarrow U_y .
\]
The summands are independent of the transports, since two choices
of $g_i$ differ on the right by an element of $H_{p_i}$.  The sum
is independent of the ordering.  It is a retraction, and
$\Pi_{gy}=g\Pi_y g^{-1}$, since we may use the same marked points
and the transports $gg_i$.  On each piece the formula has
constructible graph by quantifying over the points and transports;
its single-valuedness is precisely what the independence checks
ensure.  Applying the rational-family argument above to
$\ker\Pi_y$ gives the desired invariant complement.
\end{proof}

\subsection{Extracting a map between simple factors}

\begin{lemma}\label{lem:factor-extraction}
If a line $\mathcal L$ is a subquotient of
$\mathcal A\otimes\mathcal B^\vee$, then for some simple
subquotients $\mathcal A'$ of $\mathcal A$ and $\mathcal B'$ of
$\mathcal B$ there is an isomorphism
\[
 \mathcal L\otimes\mathcal B'\ \simeq\ \mathcal A'.
\]
\end{lemma}

\begin{proof}
Filter $\mathcal A$ and $\mathcal B$ by simple factors, dualizing
the second filtration in reverse order.  First filter the tensor
product by the first factor, and refine each successive quotient
by the second filtration.  The resulting pieces are
$\mathcal A'\otimes(\mathcal B')^\vee$.  Write the given line as
$V/U$ and the tensor filtration as $(D_j)$.  At the first $j$
for which $V\cap D_j$ maps nontrivially to the line, it maps onto
it, and $V\cap D_{j-1}\subset U$.  Thus the image of $V\cap D_j$
in $D_j/D_{j-1}$ still surjects onto the line.
Proposition~\ref{prop:flag-split} splits the kernel in this image.
Hence the line embeds in the piece, giving by evaluation a nonzero
map $\mathcal L\otimes\mathcal B'\to\mathcal A'$.  Its kernel
and image are invariant; simplicity on both sides gives the
isomorphism.
\end{proof}

\subsection{The coefficient obstruction}

For the next result the substitutions on the full torus must be
\emph{linear monomial}: pullback sends $u^a$ to another monomial
with coefficient one.  Write $A_x^{(n)},B_x^{(n)}$ for the
products in the original variable, evaluating each later matrix
after the accumulated substitution.

\begin{proposition}\label{prop:finite-coefficient}
Assume the substitutions are linear monomial.
Let $\mathcal A,\mathcal B$ have frames in which all entries of
$A_x^{(n)},B_x^{(n)}$, for almost every $x$ and every $n\ge1$,
are Laurent polynomials with coefficients in a fixed finite set.
Let $\mathcal L$ have multiplier $c_x u^{p_x}$ in some frame,
where $c_x\in\mathbb C^\times$ and $p_x\in\mathbb Z^k$.  If
\[
 \left|c_x^{(n)}\right|
 :=\prod_{j=0}^{n-1}|c_{S^jx}|\longrightarrow\infty
 \quad\text{or}\quad 0
 \qquad\text{almost surely},
\]
there is no isomorphism $\mathcal L\otimes\mathcal B'\simeq
\mathcal A'$ for nonzero subquotients $\mathcal A'$ of $\mathcal A$
and $\mathcal B'$ of $\mathcal B$.
\end{proposition}

\begin{proof}
Suppose there is such an isomorphism.  Write the two subquotients
as $V_A/U_A$ and $V_B/U_B$.  In the indicated line frame lift the
map to a matrix $P_x/q_x$ on the ambient spaces, with $P_x$
Laurent and $q_x$ a nonzero Laurent polynomial.  To do so, lift
a basis of each quotient into its numerator, realize the map on
the chosen lifts, send $U_B$ and a complement of $V_B$ to zero,
and clear denominators.  Choose Laurent columns $R_x$ spanning
$V_B$ and Laurent rows $D_x$ whose common kernel on $V_A$ is
$U_A$, by the same procedure applied to bases and functionals.
All these choices are measurable.

Put $y=S^nx$, $w=Q_x^{(n)}u$.  The iterated multiplier is
$c_x^{(n)}u^{p_{x,n}}$, where $c_x^{(n)}$ is the product of the
scalars.  Starting on the columns $R_x$, the two orders of
transport and application of the lifted map agree modulo $U_A$
at $y$.  Apply $D_y$ and clear the two denominators to get
\begin{align}
 &q_y(w)D_y(w) A_x^{(n)}(u)P_x(u)R_x(u) \notag\\
 &\qquad =c_x^{(n)}u^{p_{x,n}}\,
 q_x(u)D_y(w)P_y(w) B_x^{(n)}(u)R_x(u).
 \label{eq:finite-coefficient}
\end{align}
Neither matrix is zero: the columns cover the source quotient,
the resulting map is invertible there and the rows separate the
target quotient.

Choose a positive-measure set of targets $y$ on which the lists
of monomials in $q_y,D_y,P_y$ are fixed, and collect their
coefficients into a vector $a(y)$.  This is possible since only
countably many lists occur.  For a \emph{fixed} source $x$, every
coefficient on either side of \eqref{eq:finite-coefficient}, after
omitting $c_x^{(n)}u^{p_{x,n}}$, is one of finitely many
polynomials in $a(y)$ of degree at most two.  Indeed, fix the
matrix indices in one summand, one monomial from each endpoint
factor and the desired output exponent.  After the substitution
at $y$ these choices determine exactly which exponent is needed
from the single long product.  Its coefficient lies in the given
finite set enlarged by zero.  There are only finitely many choices
to sum over, independently of $n$.  Thus even coincidences between
the resulting exponents are accounted for.  The degree bound
counts just the two target factors on each side.

It remains to prevent these finitely many expressions from being
arbitrarily small without vanishing.  Let $h(y)$ list all monomials
of degree at most two in $a(y)$, including $1$.  Among complex
linear subspaces containing $h(y)$ on a positive-measure subset
of the chosen targets, choose $W$ of least dimension.  Restrict to
the set $F$ of those targets with $h(y)\in W$ and let $\nu$ be
the law of $h$ there under normalized restriction.  No proper
hyperplane of $W$ has positive $\nu$-measure, by minimality.

For almost every $x$ the visits $S^nx\in F$ bring $h(S^nx)$
infinitely often into every neighborhood of every point of
$\operatorname{supp}\nu$.  This follows by applying the ergodic
theorem to $F\cap h^{-1}(O)$ for all members $O$ of a countable
topological base with $\nu(O)>0$.  Fix such an $x$ satisfying the
identities and the multiplier hypothesis.  Only \emph{now} form
its finite list of coefficient expressions, viewed as linear
forms on $W$.  Choose a point of $\operatorname{supp}\nu$ outside
the kernels of all forms not identically zero on $W$.  In some
neighborhood of that point, all those forms have modulus between
two constants $0<\alpha\le\beta<\infty$.

At the infinitely many corresponding visits, compare a nonzero
coefficient in \eqref{eq:finite-coefficient} with its counterpart
on the right, allowing for the shift $p_{x,n}$.  We get
$\alpha/\beta\le |c_x^{(n)}|\le\beta/\alpha$, a contradiction.
No independence between the two endpoints was used.
\end{proof}

It is finiteness of the coefficient set, not a bound on coefficient
moduli, that made the list finite.  Translations in the phase
substitution could introduce arbitrary scalar phases and invalidate
that step.  This is why the last argument uses the full lattice.

\section{Conclusion of the proof}\label{sec:end}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
First let $T$ be an ordinary IET and suppose there is a nonzero
weakly stable vector. On the ergodic
state process of Section~\ref{sec:charts}, the original-clock
construction of Section~\ref{sec:clock} and the matrix measures
of Section~\ref{sec:gram} give the trace identity used in
Section~\ref{sec:boundary}.  Dualizing the test-matrix quotient
there gives a line $\mathcal L$ of multiplier $b_X$ as a
subquotient of
\[
 E\otimes\bar E
   =\operatorname{Hom}\bigl((\bar E)^\vee,E\bigr)
 \qquad\text{over }\mathbb C(\Delta_X).
\]
Apply Lemma~\ref{lem:factor-extraction} to $\mathcal A=E$ and
$\mathcal B=(\bar E)^\vee$.  It gives an isomorphism
$\mathcal L\otimes\mathcal B'\simeq\mathcal A'$ between the
indicated simple factors, with the line twist on the source.

Each simple factor can be realized as a subquotient of one of
the successive pieces in the corresponding filtration of
Section~\ref{sec:duality}: intersect its numerator with that
filtration and take the first nonzero image in the simple
quotient.  The image is then the whole quotient.  The middle
piece in either filtration is a subquotient of the forward
prefix object $E$ by twisted duality.  The other pieces are
monomial permutation objects.  Taking preimages of subspaces
in a quotient realizes a subquotient of a subquotient in the
original object.  We may therefore transport the isomorphism to
the resulting subquotients of two ambient objects whose long
products have coefficients in
$\{0,1,-1\}$.  In particular we have used no coefficient estimate
for inverse prefix products.

On $\Delta_X$ the substitutions are linear monomial, even though
their expression on a conditional fibre can be affine.  The
multiplier product is $b_n\ge b_{\min}^n\to\infty$.
Proposition~\ref{prop:finite-coefficient} rules out exactly this
isomorphism. Thus \eqref{eq:limsup} holds for every ordinary IET.

Finally, let $T$ have flips and take $S$ and $\pi$ from
Proposition~\ref{prop:cover}. If $f\ne0$, then $\|f\circ\pi\|_2=\|f\|_2>0$.
Applying the result just proved to $S$ and using \eqref{eq:cover} gives
\[
 \limsup_{n\to\infty}|\langle U_T^n f,f\rangle|
 =\limsup_{n\to\infty}|\langle U_S^n(f\circ\pi),f\circ\pi\rangle|>0.
\]
This proves \eqref{eq:limsup} in full generality. The spectral
conclusions now follow from Section~\ref{sec:spectral}.
\end{proof}

\paragraph{Provenance.}
Sohail Farhangi posed the problem and directed the project.
OpenAI's ChatGPT and Codex generated the manuscript and the proposed
proof, and were used to search the literature and check the arguments. No independent human verification or formal proof
certification is claimed.

\Needspace{10\baselineskip}


\begin{thebibliography}{99}
\markright{References}
\small
\setlength{\itemsep}{4pt plus 1pt}
\bibitem{Ageev}
O.~N. Ageev,
\href{https://doi.org/10.1007/s10883-009-9079-7}{Nonsingular $\alpha$-rigid maps},
\emph{J. Dyn. Control Syst.} \textbf{15} (2009), 449--452.

\bibitem{AF}
A. Avila and G. Forni,
\href{https://annals.math.princeton.edu/2007/165-2/p07}{Weak mixing for interval exchange transformations and translation flows},
\emph{Ann. of Math.} (2) \textbf{165} (2007), 637--664.

\bibitem{AFS}
A. Avila, G. Forni and P. Safaee,
\href{https://doi.org/10.1007/s00039-023-00625-y}{Quantitative weak mixing for interval exchange transformations},
\emph{Geom. Funct. Anal.} \textbf{33} (2023), 1--56.

\bibitem{Berk}
P. Berk,
\emph{On disjointness of 3-IETs from mixing and lightly mixing systems},
preprint (2026), \arx{2610.16657v1}.

\bibitem{BS}
A.~I. Bufetov and B. Solomyak,
\href{https://doi.org/10.1007/s11854-020-0127-2}{A spectral cocycle for substitution systems and translation flows},
\emph{J. Anal. Math.} \textbf{141} (2020), 165--205. See also \arx{1802.04783}.

\bibitem{Chaika}
J. Chaika,
\href{https://annals.math.princeton.edu/2012/175-1/p06}{Every ergodic transformation is disjoint from almost every interval exchange transformation},
\emph{Ann. of Math.} (2) \textbf{175} (2012), 237--253.

\bibitem{DP}
F. Dolce and D. Perrin,
\href{https://doi.org/10.1051/ita/2017004}{Interval exchanges, admissibility and branching Rauzy induction},
\emph{RAIRO Theor. Inform. Appl.} \textbf{51} (2017), 141--166.

\bibitem{DS}
I. Dynnikov and A. Skripchenko,
\href{https://doi.org/10.3934/jmd.2017010}{Minimality of interval exchange transformations with restrictions},
\emph{J. Mod. Dyn.} \textbf{11} (2017), 219--248.
See also \arx{1510.03707}.

\bibitem{ElA}
E.~H. El Abdalaoui,
\href{https://doi.org/10.1007/s10883-009-9076-x}{On the spectrum of $\alpha$-rigid maps},
\emph{J. Dyn. Control Syst.} \textbf{15} (2009), 453--470.
See also \arx{0902.2622v4}.

\bibitem{ENR}
E.~H. El Abdalaoui, A. Nogueira and T. de la Rue,
\href{https://nyjm.albany.edu/j/2005/11-5p.pdf}{Weak mixing of maps with bounded cutting parameter},
\emph{New York J. Math.} \textbf{11} (2005), 81--87.

\bibitem{FMZ}
S. Farhangi, J. Moreira and R. Zelada,
\emph{Multipliers and disjointness from mixing},
preprint (2026), \arx{2604.12915v2}.

\bibitem{Fay}
B. Fayad,
\href{https://webusers.imj-prg.fr/~bassam.fayad/singular.pdf}{Smooth mixing flows with purely singular spectra},
\emph{Duke Math. J.} \textbf{132} (2006), 371--391.

\bibitem{FK}
B. Fayad and R. Krikorian,
\href{https://www.imj-prg.fr/wp-content/uploads/2020/prix/fayad2018.pdf}{Some questions around quasi-periodic dynamics},
in \emph{Proceedings of the International Congress of Mathematicians,
Rio de Janeiro, 2018}, vol.~III, 1927--1950. See also \arx{1809.10375}.

\bibitem{FL04}
K. Fr\k{a}czek and M. Lema\'nczyk,
\href{https://doi.org/10.1017/S0143385704000112}{A class of special flows over irrational rotations which is disjoint from mixing flows},
\emph{Ergodic Theory Dynam. Systems} \textbf{24} (2004), 1083--1095.

\bibitem{FL05}
K. Fr\k{a}czek and M. Lema\'nczyk,
\href{https://doi.org/10.4064/fm185-2-2}{On disjointness properties of some smooth flows},
\emph{Fund. Math.} \textbf{185} (2005), 117--142.

\bibitem{GL}
N. Guelman and I. Liousse,
\href{https://doi.org/10.5802/aif.3502}{Uniform perfectness for interval exchange transformations with or without flips},
\emph{Ann. Inst. Fourier (Grenoble)} \textbf{72} (2022), 1477--1501.

\bibitem{Guenais}
M. Guenais,
\href{https://doi.org/10.24033/bsmf.2342}{Singularit\'e des produits de Anzai associ\'es aux fonctions caract\'eristiques d'un intervalle},
\emph{Bull. Soc. Math. France} \textbf{127} (1999), 71--93.

\bibitem{Jay}
M. Jay,
\href{https://perso.ens-rennes.fr/magali.jay/report_M2R.pdf}{\emph{Group of interval exchange transformations}},
Master 2 research internship report, Institut Fourier,
Universit\'e Grenoble Alpes, 2021.

\bibitem{KL}
A. Kanigowski and M. Lema\'nczyk,
\href{https://doi.org/10.1007/978-1-0716-2388-6_511}{Spectral theory of dynamical systems},
in C.~E. Silva and A.~I. Danilenko (eds.), \emph{Ergodic Theory},
Springer, New York, 2023, 109--148.
See \arx{2006.11616}, \S11.2.1, p.~31.

\bibitem{Katok}
A.~B. Katok,
\href{https://doi.org/10.1007/BF02760655}{Interval exchange transformations and some special flows are not mixing},
\emph{Israel J. Math.} \textbf{35} (1980), 301--310.

\bibitem{KS}
A.~B. Katok and A.~M. Stepin,
\href{https://doi.org/10.1070/RM1967v022n05ABEH001227}{Approximations in ergodic theory},
\emph{Russian Math. Surveys} \textbf{22} (1967), no.~5, 77--102.

\bibitem{Keane}
M. Keane,
\href{https://doi.org/10.1007/BF01236981}{Interval exchange transformations},
\emph{Math. Z.} \textbf{141} (1975), 25--31.

\bibitem{Lem08}
M. Lema\'nczyk,
\href{https://www-users.mat.umk.pl/~mlem/files/msri08.pdf}{\emph{On non-mixing of interval exchange transformations}},
lecture notes, 2008.

\bibitem{Lem09}
M. Lema\'nczyk,
\href{https://doi.org/10.1007/978-0-387-30440-3_511}{Spectral theory of dynamical systems},
in R.~A. Meyers (ed.), \emph{Encyclopedia of Complexity and Systems
Science}, Springer, New York, 2009, 8554--8575.

\bibitem{LS18}
A. Linero Bas and G. Soler L\'opez,
\href{https://doi.org/10.1017/etds.2017.5}{Minimal interval exchange transformations with flips},
\emph{Ergodic Theory Dynam. Systems} \textbf{38} (2018), 3101--3144.

\bibitem{LS23}
A. Linero Bas and G. Soler L\'opez,
\href{https://doi.org/10.1016/j.jde.2023.02.017}{Minimal non uniquely ergodic IETs with flips},
\emph{J. Differential Equations} \textbf{360} (2023), 232--259.

\bibitem{MMY}
S. Marmi, P. Moussa and J.-C. Yoccoz,
\href{https://doi.org/10.1112/plms/pdp037}{Affine interval exchange maps with a wandering interval},
\emph{Proc. Lond. Math. Soc.} (3) \textbf{100} (2010), 639--669.
See also \arx{0805.4737}.

\bibitem{Masur}
H. Masur,
\href{https://doi.org/10.2307/1971341}{Interval exchange transformations and measured foliations},
\emph{Ann. of Math.} (2) \textbf{115} (1982), 169--200.

\bibitem{PL}
M. Miller, notes by B. Tshishiku,
\href{https://bena-tshishiku.github.io/files/papers/Poincare-duality-local-coefficients.pdf}{\emph{Local coefficients and Poincar\'e duality}},
lecture notes, 15 July 2016.

\bibitem{Milne}
J.~S. Milne,
\href{https://www.jmilne.org/math/Books/iAG2022.pdf}{\emph{Algebraic Groups: The Theory of Group Schemes of Finite Type over a Field}},
Cambridge Studies in Advanced Mathematics, vol.~170,
Cambridge University Press, 2017; online edition, 2022.

\bibitem{Nogueira}
A. Nogueira,
\href{https://doi.org/10.1017/S0143385700005150}{Almost all interval exchange transformations with flips are nonergodic},
\emph{Ergodic Theory Dynam. Systems} \textbf{9} (1989), 515--525.

\bibitem{NPT}
A. Nogueira, B. Pires and S. Troubetzkoy,
\href{https://doi.org/10.1088/0951-7715/26/2/525}{Orbit structure of interval exchange transformations with flip},
\emph{Nonlinearity} \textbf{26} (2013), 525--537.

\bibitem{Oseledets}
V.~I. Oseledets,
\href{https://www.mathnet.ru/eng/dan32347}{The spectrum of ergodic automorphisms},
\emph{Dokl. Akad. Nauk SSSR} \textbf{168} (1966), no.~5, 1009--1011 (Russian).

\bibitem{RS1}
H. Rajabzadeh and P. Safaee,
\href{https://doi.org/10.4171/JEMS/1687}{Nondegeneracy of the spectrum of the twisted cocycle for interval exchange transformations},
\emph{J. Eur. Math. Soc.}, published online 2025.

\bibitem{RS2}
H. Rajabzadeh and P. Safaee,
\href{https://doi.org/10.5802/jep.363}{Twisted cocycle for interval exchange transformations: invariant structures and Lyapunov spectrum},
\emph{J. \'Ec. polytech. Math.} \textbf{14}, 215--248,
published online 21 December 2026.
See also \arx{2501.16824}.

\bibitem{Rauzy}
G. Rauzy,
\href{https://doi.org/10.4064/aa-34-4-315-328}{\'Echanges d'intervalles et transformations induites},
\emph{Acta Arith.} \textbf{34} (1979), 315--328.

\bibitem{Robertson}
D. Robertson,
\href{https://doi.org/10.1017/etds.2017.31}{Mild mixing of certain interval-exchange transformations},
\emph{Ergodic Theory Dynam. Systems} \textbf{39} (2019), 248--256.
See also \arx{1609.06003}.

\bibitem{ST}
A. Skripchenko and S. Troubetzkoy,
\href{https://doi.org/10.1112/jlms.12099}{On the Hausdorff dimension of minimal interval exchange transformations with flips},
\emph{J. Lond. Math. Soc.} (2) \textbf{97} (2018), 149--169.

\bibitem{Veech82}
W.~A. Veech,
\href{https://doi.org/10.2307/1971391}{Gauss measures for transformations on the space of interval exchange maps},
\emph{Ann. of Math.} (2) \textbf{115} (1982), 201--242.

\bibitem{Veech84}
W.~A. Veech,
\href{https://doi.org/10.2307/2374396}{The metric theory of interval exchange transformations. I. Generic spectral properties},
\emph{Amer. J. Math.} \textbf{106} (1984), 1331--1359.

\bibitem{Yancey}
K.~B. Yancey,
\href{https://doi.org/10.1090/conm/678/13654}{Dynamics of self-similar interval exchange transformations on three intervals},
in \emph{Ergodic Theory, Dynamical Systems, and the Continuing
Influence of John C. Oxtoby}, Contemp. Math. \textbf{678},
Amer. Math. Soc., Providence, RI, 2016, 297--316.
\end{thebibliography}
\end{document}